\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,amsmath}
\usepackage[margin=28mm]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=magenta,citecolor=magenta,urlcolor=magenta]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem*{theorema}{Theorem A}
\newtheorem*{theoremb}{Theorem B}
\newtheorem*{theoremc}{Theorem C}
\newtheorem*{theoremd}{Theorem D}
\newtheorem*{theoreme}{Theorem E}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{definition}

\begin{document}

\title[Quantum isometry groups]{Quantum isometry groups and ramifications}

\author{T. Banica and C. Fable}

\begin{abstract}
We discuss the quantum isometry groups, in 4 directions: group duals, finite graphs, infinite graphs, and noncompact spaces of Lie type. For the dual of a discrete group $\Gamma$, we use the counting of the walks on the Cayley graph in order to show that the quantum isometry group $G^+(\widehat{\Gamma})$ follows the block structure of this graph, as in the finite graph case: the bridges produce a quantum group $H_{nm}^+$, having partial isometries as coordinates, and the free factors having no cut vertices produce free wreath products. This applies to the plain groups, and gives the laws of the main characters. For the infinite graphs $X$, we show that the quantum partial automorphisms commuting with the adjacency matrix form the one-point compactification of the quantum group $G^+(X)$ of Rollier and Vaes. On the Lie side, we show that the universal real linear quantum group acting affinely on the free real space $\mathbb R^N_+$, by preserving the distance, is a free Euclidean quantum group $E_N^+$.
\end{abstract}

\maketitle

{\baselineskip=13pt\tableofcontents}

\section*{Introduction}

Given a finite graph $X$, with adjacency matrix $d$, its quantum automorphism group $G^+(X)$ is the compact quantum group whose algebra of functions is generated by the entries of a magic matrix $u$, having projections as entries, which sum up to $1$ on each row and each column, subject to the relation $du=ud$. This definition is from \cite{ban}, and came after an earlier definition of Bichon \cite{bi2}, where the quantum group is in general smaller. The quantum group $G^+(X)$ contains the usual automorphism group $G(X)$, and the inclusion $G(X)\subset G^+(X)$ can be proper, a basic example being the square, whose quantum automorphism group is the hyperoctahedral quantum group $H_2^+$. The theory was transformed by the advanced computational work of Schmidt \cite{sch}, then by the work of Lupini, Man\v{c}inska and Roberson \cite{lmr}, who related $G^+(X)$ to the nonlocal games, and to the quantum isomorphisms of graphs, and then by the discovery by Man\v{c}inska and Roberson \cite{mro} of the fact that all this is governed by the planar graphs, in the same way as the free quantum groups are governed by the noncrossing partitions. See \cite{int}.

In the continuous case, the objects generalizing $G^+(X)$ are the quantum isometry groups of the noncommutative manifolds, introduced by Goswami in \cite{gos}, and then by Bhowmick and Goswami in \cite{bgo}, in the spectral triple setting of Connes, with many examples being worked out in \cite{bg2}, see the book \cite{gbh}. For a finite graph $X$, regarded as a manifold of dimension 0, with a suitable Laplacian, the quantum isometry group is $G^+(X)$, see \cite{bgs}, and for the classical compact connected manifolds, the quantum isometry groups are classical, by a result of Goswami \cite{go2}. In the noncommutative setting, however, there are many interesting examples, and the subject has ramified, in several directions, which have developed quite independently:

\medskip

(1) Group duals. Given a discrete group $\Gamma$, with a finite generating set $S=S^{-1}$, the dual $\widehat{\Gamma}$ is a noncommutative manifold, with Dirac operator given by the word length, and its quantum isometry group $G^+(\widehat{\Gamma})$ was constructed by Bhowmick and Skalski in \cite{bhs}. This is the universal compact quantum group acting on the group algebra of $\Gamma$, by preserving the trace, and the linear span of $S$. For the free groups, and for the free powers of cyclic groups, $G^+(\widehat{\Gamma})$ was computed in \cite{bs1,bs2}, and then Goswami and Mandal developed in \cite{gma} a systematic study, with general results for the abelian groups and for the groups having polynomial growth, and with explicit computations for many direct products and free products of cyclic groups, and for some Baumslag-Solitar and Coxeter groups, which was continued by Mandal in \cite{ma2,man}. For many groups, including the symmetric groups \cite{lso} and certain dihedral groups \cite{tqi}, $G^+(\widehat{\Gamma})$ is as small as possible, namely a doubling of $\widehat{\Gamma}$ itself, see \cite{sso}.

\medskip

(2) Finite graphs. Here many structure results are now available. In particular, the quantum isomorphisms preserve the block structure of the graphs, by Freslon, Meunier and Pournajafi \cite{fmp}, and the quantum automorphism groups of the trees, of the forests, and of more general graphs, can be computed in terms of free products and free wreath products. See \cite{dfk,dkr,fm2,meu}.

\medskip

(3) Infinite graphs. For a connected locally finite graph $X$, Rollier and Vaes constructed in \cite{rva} the quantum automorphism group $G^+(X)$, as a locally compact quantum group, with the Haar weights coming from a tensor category of planar graphs. They also discovered that for the Cayley graph of a pair $(\Gamma,S)$ as above, this category has a fiber functor, whose compact quantum group is $G^+(\widehat{\Gamma})$. Thus, the representation theory of the quantum isometry groups in (1) depends only on the Cayley graph. See also \cite{gsk,rol,voi}.

\medskip

(4) Lie type. The isometry groups of the noncompact Riemannian manifolds, such as the Euclidean groups, are Lie groups, and their free analogues should be locally compact quantum groups, in the sense of Kustermans and Vaes \cite{kva}. Here almost nothing is known, the problem being that in the noncompact case the Haar weights do not come for free.

\medskip

Our aim here is to discuss these 4 directions, and the relations between them, with a number of new results. Let us begin with the group duals. In view of (3), the idea is very simple: counting walks on the Cayley graph is a planar operation, so the walk counts produce intertwiners for $G^+(\widehat{\Gamma})$, and the generators of $\Gamma$, or the pairs of generators, which can be distinguished by counting walks cannot be mixed by $G^+(\widehat{\Gamma})$. Our first result concerns the bridges of the Cayley graph, which are the edges whose removal disconnects the graph:

\begin{theorema}
Let $\Gamma$ be a discrete group, with a finite generating set $S=S^{-1}$, and let $S_0\subset S$ be the set of generators corresponding to the bridges of the Cayley graph. Then $\Gamma=\Gamma_0*\Gamma'$, with $\Gamma_0=<S_0>$ being a group of type $F_n*\mathbb Z_2^{*m}$, with its standard generators, and with $\Gamma'=<S-S_0>$, and the bridges are recognized by the walk counts. We have
$$G^+(\widehat{\Gamma})=H_{nm}^+\,\widehat{*}\,G^+(\widehat{\Gamma}')$$
where $H_{nm}^+\subset U_{2n+m}^+$ is the quantum group from \cite{bs1}, whose coordinates are partial isometries.
\end{theorema}

Here $\widehat{*}$ is the dual free product of Wang \cite{wan}. The quantum groups $H_{nm}^+=G^+(\widehat{\Gamma}_0)$ correspond to the case where the Cayley graph is a tree, and at $m=0$ we recover the computation for the free groups from \cite{bs1}. When $n,m\neq0$ the quantum group $H_{nm}^+$ is not a dual free product, which explains the case left open in \cite{gma}, where generators of order $2$ and $\infty$ are both present, and we will show that the quantum groups $H_{nm}^+$ with $2n+m=N$ fixed are monoidally equivalent, and are not isomorphic. Once the bridges removed, we are left with the bridgeless case. Our second result is:

\begin{theoremb}
Let $\Gamma=\Lambda_1^{*n_1}*\ldots*\Lambda_k^{*n_k}$, with the generating set coming from generating sets of the groups $\Lambda_a$, whose Cayley graphs are assumed to have no cut vertices, and to have different numbers of closed walks of some length. Then
$$G^+(\widehat{\Gamma})=\widehat{*}_a\left(G^+(\widehat{\Lambda}_a)\wr_*S_{n_a}^+\right)$$
with $\wr_*$ being the free wreath product of Bichon \cite{bi3}.
\end{theoremb}

Here the point is that the pairs of generators belonging to the same free factor can be distinguished from the other pairs by counting walks, precisely because of the absence of cut vertices. The Cayley graphs of the finite groups never have cut vertices, so the above results apply to the plain groups, which are by definition the free products of finitely many finite groups, and copies of $\mathbb Z$, see \cite{epi,has}. Thus, for a group of type $\Gamma=F_n*\mathbb Z_2^{*m}*A_1^{*n_1}*\ldots*A_k^{*n_k}$, with $A_a$ being finite groups of order $\geq3$, with arbitrary generating sets, whose Cayley graphs have different numbers of closed walks of some length, $G^+(\widehat{\Gamma})$ is the dual free product of $H_{nm}^+$ and of the quantum groups $G^+(\widehat{A}_a)\wr_*S_{n_a}^+$. For the cyclic groups, with their standard generators, where $G^+(\widehat{\mathbb Z}_c)$ is the dihedral group at $c\neq4$, this unifies the results from \cite{bs1,bs2,gma,ma2}.

These results are the analogues, for the group duals, of what is known for the finite graphs, and the proofs are in the same spirit. The walk counting technique goes back to Fulton \cite{ful}, the blocks, and in particular the bridges, are known from \cite{fmp} to be preserved by the quantum isomorphisms of the finite graphs, and formulae of this type, for the quantum automorphism groups of the finite graphs, were obtained in \cite{dfk}, by using a free inhomogeneous wreath product operation. Also, for the group duals, the quantum group preserving both the word length and the block length of a free product was constructed in \cite{bs3}, and our result shows that, in the absence of cut vertices, the block length is automatically preserved. What is different here is that the fundamental representation of $G^+(\widehat{\Gamma})$ is not magic, being indexed by the generators, and not by the vertices of the graph, and that the bridges can come from copies of $\mathbb Z$, which is what produces the partial isometries, and the quantum groups $H_{nm}^+$ with $n\neq0$. In addition, we will show that in general, when the free factors are not assumed to be distinguished by their closed walks, $G^+(\widehat{\Gamma})$ has a simple presentation, in terms of a magic matrix permuting the free factors, via quantum isomorphisms between their duals, with the group $\mathbb Z_4*(\mathbb Z_2\times\mathbb Z_2)$ being a basic example where the free factors are mixed. For the finite graphs, this is the situation where the answer depends on the quantum isomorphism algebras, see \cite{dfk}.

We compute as well the laws of the main characters. The compound free Poisson law $\pi_\rho$ associated to a positive measure $\rho$ is the law having as free cumulants the moments of $\rho$. We denote by $\mu_c$ the law of $g+g^{-1}$ in the group algebra of $\mathbb Z_c$, with $3\leq c\leq\infty$, and by $\mu_2$ the law of the generator of $\mathbb Z_2$, with respect to the canonical trace.

\begin{theoremc}
For a free product of cyclic groups, with its standard generators, the main character of $G^+(\widehat{\Gamma})$ is a sum of free variables, coming from the components. When $2n+m\geq4$ the component coming from $H_{nm}^+$ follows the law $\pi_{\mu_2}$, and when $n_c\geq4$ the component coming from the generators of order $c$ follows the law $\pi_{\mu_c/2}$ at $c\neq4$, and the law $\pi_{\mu_\infty/2}$ at $c=4$.
\end{theoremc}

In comparison, the image of the main character in the group algebra of $\Gamma$ follows the Kesten measure \cite{kes}, suitably rescaled, which is $\mu_\infty^{\boxplus n}\boxplus\mu_2^{\boxplus m}\boxplus_c\mu_c^{\boxplus n_c}$. Thus, the passage to the quantum isometry group replaces the free convolution powers by compound free Poisson laws, which do not depend on the multiplicities. The laws at $c\neq4$ are from \cite{bs2}, in a different formulation, and the law at $c=4$, where the square behaves like the circle, is a consequence of the results in \cite{lta,ma2}.

Let us discuss now the infinite graphs. In the compact case, due to Woronowicz \cite{wo1}, the starting object is an algebra, given by generators and relations, with the Haar state coming afterwards, as a theorem. For a locally finite graph $X$, with adjacency matrix $d$, such an algebra is provided by the quantum partial permutations, see \cite{qpp}, which are in the spirit of the quantum semigroups of Soltan \cite{so1,so2}, and of the infinite quantum permutations of Goswami and Skalski \cite{gsk}. We consider the universal unital $C^*$-algebra $C(\dot{G}^+(X))$ generated by the entries of a submagic matrix $u$, with orthogonal projections in each row and column, satisfying $du=ud$, and we have:

\begin{theoremd}
For a connected locally finite graph $X$, the kernel of the character $\varepsilon_0$ of $C(\dot{G}^+(X))$ coming from the empty map is the universal $C^*$-algebra $C_0(G^+(X))$ of the quantum automorphism group $G^+(X)$. Thus $\dot{G}^+(X)$ is the one-point compactification of $G^+(X)$, with the empty map as point at infinity, and when the automorphism group $G(X)$ is noncompact, the classical version $\dot{G}(X)$ is the one-point compactification of $G(X)$.
\end{theoremd}

The first assertion comes from \cite{qpp}, combined with \cite{rva}, and the point is that the unital algebra comes first, with the local compactness being a property, which holds here, by \cite{rva}. The algebra $C(\dot{G}^+(X))$ makes sense for the disconnected graphs too, where $G^+(X)$ is in general not locally compact \cite{rva}, and for the finite graphs whose quantum isomorphic components are isomorphic, we will show that we obtain partial free wreath products $G^+(Y)\wr_*\widetilde{S}_n^+$, having as quotients the free wreath products which compute the quantum automorphism groups \cite{bi3,dkr,meu}. On the other hand, the only invariant state of the compactification is the evaluation at the empty map, so the existence of the Haar weights remains an analytic theorem. We will discuss as well the free versions $G^+(X)$ of the compactly generated totally disconnected groups, with respect to their Cayley-Abels graphs $X$, which depend on the graph, even up to monoidal equivalence. The main example is the automorphism group of the regular tree, whose free version has a tensor category given by noncrossing partitions, having as fiber functors the quantum groups $H_{nm}^+$ from Theorem A.

On the Lie side, we use linear quantum groups $G\subset GL_N^+(\mathbb C)$, given by Hopf $*$-algebras $\mathcal O(G)$ generated by the entries of a matrix $u$ and of its inverse. The Hopf algebra $\mathcal O(GL_N^+)$ that we use is the well-known Hopf algebra of $U_N^+$, and the point is that, besides the compact involution $u_{ij}^*=(u^{-1})_{ji}$, it has a second involution, $u_{ij}^*=u_{ij}$, which defines a real form $GL_N^+(\mathbb R)$. Similarly, the free orthogonal Hopf algebras have real forms $O_{pq}^+$. Each such $G$ has matricial points, forming locally compact spaces $G^{(k)}$, as in \cite{bbi}, with products $G^{(k)}\times G^{(l)}\to G^{(kl)}$, and local compactness becomes a property, which can hold or not. The simplest noncompact free object is the free real space $\mathbb R^N_+$, from \cite{cfb}, whose coordinates $x_1,\ldots,x_N$ are free and self-adjoint, with $\Delta(x_i)=x_i\otimes1+1\otimes x_i$. We will show that at $N\geq2$ this is not the dual of a locally compact group, in the sense that no such group has the corresponding representations, with the proof using the solution of Hilbert's fifth problem, and the fact that the matrix algebras have no common polynomial identity. Regarding now the quantum isometries of the free real space, the result is as follows:

\begin{theoreme}
The stabilizer $E_N^+$ of a null vector in $O_{N+1,1}^+$ is the quantum group generated by an orthogonal matrix $w=(w_{ij})$ and by a vector $b=(b_i)$, with self-adjoint entries, with the relations $\sum_i[w_{ij},b_i]=0$. It contains $O_N^+$ and $\mathbb R^N_+$, and it is the universal real linear quantum group acting affinely on $\mathbb R^N_+$, by preserving the distance.
\end{theoreme}

We believe that $E_N^+$ and $GL_N^+(\mathbb R)$ with $N\geq2$, and the noncompact $O_{pq}^+$ with $(p,q)\neq(1,1)$, are not locally compact, in the sense of our definition, which uses the finite dimensional representations, this being conjectural. The mechanism is that the liberation replaces the products of tori by free products, and a free product of nondiscrete locally compact groups is not locally compact \cite{mni}, see also \cite{chi}. Summarizing, the quantum isometry groups come with Haar weights in the compact case, where the toral groups are discrete, and in the totally disconnected case, but probably not in the connected noncompact case. At the level of tensor categories, the passage from all partitions to the noncrossing ones in the compact case corresponds to the passage from all bi-labeled graphs to the planar ones, in the graph case \cite{mro,rva}.

The paper is organized as follows: 1-2 deal with the group duals, with the planar intertwiners coming from the walk counts, the free products, and the trees, then 3-4 deal with the block structure of the Cayley graph, with the bridges, the blocks, the plain groups, and the laws of characters, then 5-6 deal with the infinite graphs, with the work of Rollier and Vaes, the partial symmetries, the totally disconnected groups, and the quantum partial permutations, and finally 7-8 deal with the Lie side, with the linear quantum groups, their local compactness, the free real space, and its quantum isometries.

\medskip

{\em History.} We were originally motivated by developing some abstract mathematics for the locally compact quantum groups, and other non-compact quantum groups, appearing in the context of particle physics, along the lines of our project \cite{sma}. However, as time passed by, and with time passing sometimes so fast, we ended up being more and more interested, in relation with such questions, in the quantum isometry groups and their ramifications, and we wrote the present paper. We intend to come back to physics on some other occasion.

\section{Group duals and planar intertwiners}

We use the compact quantum group formalism of Woronowicz \cite{wo1}, with the Kac type assumption $S^2=id$. Given a compact quantum group $G$, with fundamental representation $u$, we denote by $C(G)$ the corresponding universal $C^*$-algebra, and by $Hom(u^{\otimes k},u^{\otimes l})$ the spaces of intertwiners between the tensor powers of $u$, with $Fix(u^{\otimes k})=Hom(1,u^{\otimes k})$ and $End(u^{\otimes k})=Hom(u^{\otimes k},u^{\otimes k})$. We refer to \cite{int} for the general theory, and to \cite{asc,nat} for the Hopf algebra aspects. Let us start with the following definition, from \cite{rva}:

\begin{definition}\label{d11}
Let $\Gamma$ be a discrete group, with a finite generating set $S=S^{-1}$ not containing $1$. We denote by $G^+(\widehat{\Gamma})$ the compact quantum group generated by a unitary matrix $u=(u_{ts})_{t,s\in S}$, which is universal with the property that the vectors
$$\xi_k\in l^2(S^k)\quad,\quad\xi_k(s_1,\ldots,s_k)=\delta_{s_1\ldots s_k,1}$$
are fixed by the tensor powers $u^{\otimes k}$, for any $k\in\mathbb N$.
\end{definition}

Here the generating set $S$ is understood, in the notation. We write $\bar{s}=s^{-1}$, for $s\in S$, and we denote by $V$ the Hilbert space $l^2(S)$, with its standard basis $\{e_s\}$, so that $\xi_k\in V^{\otimes k}$ is the sum of the vectors $e_{s_1}\otimes\ldots\otimes e_{s_k}$, over the words $s_1\ldots s_k$ representing the unit of $\Gamma$. The Cayley graph $X$ has vertex set $\Gamma$, with edges $g-gs$, with $s\in S$. Following \cite{rva}, we have:

\begin{proposition}\label{p12}
The quantum group $G^+(\widehat{\Gamma})$ has the following properties:
\begin{enumerate}
\item We have a quotient map $C(G^+(\widehat{\Gamma}))\to C^*(\Gamma)$, given by $u_{ts}\to\delta_{ts}s$.

\item The tensor category of $G^+(\widehat{\Gamma})$ is the category of the planar bi-labeled graphs of $X$, and so depends only on the graph $X$.
\end{enumerate}
\end{proposition}

\begin{proof}
The first assertion is clear, the diagonal matrix $diag(s)$ being unitary, and fixing the vectors $\xi_k$. The second assertion is from \cite{rva}, the idea being that the planar bi-labeled graphs, in the sense of \cite{mro}, which are generated by the edge, the multiplication and the unit, produce a unitary 2-category, on which the labeling of the edges of $X$ by the elements of $S$ gives a unitary fiber functor, with the planar morphisms corresponding to the vectors $\xi_k$.
\end{proof}

In order to explain now the relation with the quantum isometries, we denote by $tr$ the canonical trace of the group algebra $\mathbb C[\Gamma]$, given by $tr(g)=\delta_{g1}$. We have the following result, which is elementary, and which will be our main tool for computations:

\begin{proposition}\label{p13}
For a unitary matrix $u=(u_{ts})_{t,s\in S}$ with entries in a unital $C^*$-algebra $A$, the following conditions are equivalent:
\begin{enumerate}
\item We have $\xi_k\in Fix(u^{\otimes k})$, for any $k$.

\item The formula $\alpha(s)=\sum_tt\otimes u_{ts}$ defines a morphism of $*$-algebras $\alpha:\mathbb C[\Gamma]\to\mathbb C[\Gamma]\otimes A$, which preserves the trace, $(tr\otimes id)\alpha=tr(.)1$.
\end{enumerate}
Moreover, if these conditions are satisfied, then $u_{ts}^*=u_{\bar{t}\bar{s}}$, for any $t,s$.
\end{proposition}

\begin{proof}
Consider the elements $X_s=\sum_tt\otimes u_{ts}$ of the algebra $\mathbb C[\Gamma]\otimes A$. We have:
$$X_{s_1}\ldots X_{s_k}=\sum_{t_1\ldots t_k}t_1\ldots t_k\otimes u_{t_1s_1}\ldots u_{t_ks_k}$$

By applying $tr\otimes id$ we obtain the sum of the elements $u_{t_1s_1}\ldots u_{t_ks_k}$ over the indices satisfying $t_1\ldots t_k=1$, which is the coefficient of the matrix $(\xi_k^*\otimes1)u^{\otimes k}$ at the index $s_1\ldots s_k$. Now since $u^{\otimes k}$ is unitary, the condition $\xi_k\in Fix(u^{\otimes k})$ is equivalent to $(\xi_k^*\otimes1)u^{\otimes k}=\xi_k^*\otimes1$. We conclude that (1) is equivalent to the following condition, for any $k$ and any $s_1,\ldots,s_k\in S$:
$$(tr\otimes id)(X_{s_1}\ldots X_{s_k})=\delta_{s_1\ldots s_k,1}$$

$(2)\implies(1)$ This is clear from the above, because $X_{s_1}\ldots X_{s_k}=\alpha(s_1\ldots s_k)$.

$(1)\implies(2)$ At $k=2$ we have $\xi_2=\sum_se_s\otimes e_{\bar{s}}$, and the condition $u^{\otimes2}\xi_2=\xi_2$ reads $\sum_su_{ts}u_{r\bar{s}}=\delta_{r\bar{t}}$, for any $t,r$. Thus the matrix $w_{sr}=u_{\bar{r}\bar{s}}$ is a right inverse of $u$, so $w=u^*$, which gives $u_{ts}^*=u_{\bar{t}\bar{s}}$, and so $X_s^*=X_{\bar{s}}$. Consider now 2 words $s_1\ldots s_k$ and $r_1\ldots r_l$, possibly empty, representing the same element of $\Gamma$, and set:
$$Y=X_{s_1}\ldots X_{s_k}-X_{r_1}\ldots X_{r_l}$$

By expanding $Y^*Y$ we obtain 4 products of the above type, coming from words which represent $1$, so we have $(tr\otimes id)(Y^*Y)=1-1-1+1=0$. But $tr\otimes id$ is faithful, because for $Y=\sum_gg\otimes a_g$ we have $(tr\otimes id)(Y^*Y)=\sum_ga_g^*a_g$, so $Y=0$. Thus $g\to X_{s_1}\ldots X_{s_k}$, with $g=s_1\ldots s_k$, is a well-defined representation of $\Gamma$ by unitaries, and so $\alpha$ is a morphism of $*$-algebras, which preserves the trace, by the above formula.
\end{proof}

Thus, $G^+(\widehat{\Gamma})$ is the universal compact quantum group acting on the dual of $\Gamma$, by preserving the trace, and the linear span of $S$. It is shown in \cite{rva} that this action extends to the reduced group algebra, and automatically preserves the spans of the words of length $k$, for any $k$, so that $G^+(\widehat{\Gamma})$ is the quantum isometry group of the spectral triple of $\widehat{\Gamma}$, with Dirac operator given by the word length, constructed in \cite{bhs}. Observe also that, in terms of the permutation matrix $J$ given by $J(e_s)=e_{\bar{s}}$, the last assertion reads $\bar{u}=JuJ$, with $\bar{u}=(u_{ts}^*)$. In particular $\bar{u}$ is unitary, and we are indeed in the Kac type case. Finally, the quotient map in Proposition \ref{p12} (1) corresponds to the coaction $\alpha(g)=g\otimes g$ of the group algebra on itself, so that $G^+(\widehat{\Gamma})$ contains the dual of $\Gamma$, as it should, the inclusion being in general far from being an isomorphism.

As a basic example, we have the cyclic groups $\mathbb Z_s$ with $s\in\{2,3,\ldots,\infty\}$, with their standard generating set $S=\{g,g^{-1}\}$, which consists of one element at order 2, and whose Cayley graphs are the segment, the cycles, and the line. The result here, from \cite{bhs}, with the algebra at order 4 being computed in \cite{bs2}, and with the quantum group itself being identified in \cite{bs3}, is as follows:

\begin{proposition}\label{p14}
The quantum groups $G^+(\widehat{\mathbb Z}_s)$ are as follows:
\begin{enumerate}
\item At $s=2$ we obtain the group $\mathbb Z_2$.

\item At $3\leq s<\infty$ with $s\neq4$ we obtain the dihedral group $\mathbb Z_s\rtimes\mathbb Z_2$, and at $s=\infty$ we obtain the orthogonal group $O_2=\mathbb T\rtimes\mathbb Z_2$.

\item At $s=4$ we obtain a copy of the hyperoctahedral quantum group $H_2^+$, which is not classical, and is infinite, the corresponding algebra being that of the group $D_\infty\times\mathbb Z_2$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let us write the fundamental representation as $u=\begin{pmatrix}a&b\\ b^*&a^*\end{pmatrix}$, with respect to the basis $g,g^{-1}$, by using Proposition \ref{p13}. At $s=2$ the result is clear. At $s\geq3$ with $s\neq4$ the elements $g^2,g^{-2},1$ are distinct, so the conditions $\alpha(g)\alpha(g^{-1})=\alpha(g^{-1})\alpha(g)=1$ give $ab=ba=0$ and $aa^*+b^*b=bb^*+a^*a=1$, and by using as well the unitarity of $u$, we conclude that $a,b$ are normal partial isometries, whose domain projections sum up to $1$. Thus the algebra is commutative, and the group is the one in the statement, with $a,b$ corresponding to the rotations and to the reflections, and with the condition $\alpha(g)^s=1$ giving $a^s+b^s=1$ at $s<\infty$. At $s=4$ we have $g^2=g^{-2}$, and the relation $ab=0$ is replaced by the weaker relation $ab+b^*a^*=0$, see \cite{bs2,bhs}, with the identification with $H_2^+$ being explained below.
\end{proof}

Observe that the phenomenon at order 4 is in agreement with Proposition \ref{p12} (2), because the cycle graphs have no quantum symmetry, except for the square. In fact, the square is also the Cayley graph of the Klein group $\mathbb Z_2\times\mathbb Z_2$, with its 2 standard generators, for which the quantum isometry group is the twisted orthogonal group $O_2^{-1}$, which coincides with the hyperoctahedral quantum group $H_2^+$, see \cite{int}. Moreover, the duals of these 2 groups are isomorphic. Indeed, with $x,y$ being the standard generators of the Klein group, and with $g$ being the standard generator of $\mathbb Z_4$, the formula
$$g\to\frac{1+i}{2}\,x+\frac{1-i}{2}\,y$$
defines a trace-preserving isomorphism of $*$-algebras $\mathbb C[\mathbb Z_4]\simeq\mathbb C[\mathbb Z_2\times\mathbb Z_2]$, which maps the span of $g,g^{-1}$ onto the span of $x,y$, the element on the right being a unitary of order 4, whose square is $xy$. Thus, by Proposition \ref{p13}, we have $G^+(\widehat{\mathbb Z}_4)=H_2^+$, with the fundamental representations being conjugate by a unitary scalar matrix, see also \cite{bs3}, and the vectors $\xi_k$ of the 2 groups correspond to each other, as checked by the program square.py. In particular $G^+(\widehat{\mathbb Z}_4)$ is monoidally equivalent to $O_2$, with the fundamental representations corresponding to each other. We will come back to this in section 4.

We discuss now our main tool, which is the construction of explicit intertwiners for the quantum group $G^+(\widehat{\Gamma})$, by counting walks on the Cayley graph. For any $g\in\Gamma$ and $k\in\mathbb N$ we denote by $N_k(g)$ the number of words of length $k$ in the generators which represent $g$, that is, the number of walks of length $k$ on $X$, from $1$ to $g$. We have $N_k(g^{-1})=N_k(g)$, by inverting the words. Our result is as follows:

\begin{proposition}\label{p15}
For the fundamental representation $u$ of $G^+(\widehat{\Gamma})$, and any $k\in\mathbb N$:
\begin{enumerate}
\item The diagonal matrix $D_k=diag(N_k(x))_{x\in S}$ belongs to $End(u)$. In particular, we have $u_{ts}=0$, unless $N_k(t)=N_k(s)$ for any $k$.

\item The linear map $T_k(e_x\otimes e_y)=N_k(xy)\sum_{zt=xy}e_z\otimes e_t$ belongs to $End(u^{\otimes2})$.

\item The linear map $E_k(e_x\otimes e_y)=\sum_{zt=xy}N_k(x^{-1}z)e_z\otimes e_t$ belongs to $End(u^{\otimes2})$.
\end{enumerate}
In addition, the maps $D_k,T_k,E_k$ are self-adjoint.
\end{proposition}

\begin{proof}
We use the fact that the vectors $\xi_k$ are fixed by the tensor powers of $u$, so that the linear maps obtained from them by tensoring with identities, composing, and taking adjoints, are intertwiners. In what follows the sums are over elements $z,t\in S$.

(1) Consider the following linear map, which intertwines $u$:
$$D=(\xi_{k+1}^*\otimes id)(id\otimes\xi_{k+1})$$

We have $D(e_x)=\sum_y\lambda_{xy}e_y$, with $\lambda_{xy}$ being the number of words $s_1\ldots s_k$ satisfying $xs_1\ldots s_k=1$ and $s_1\ldots s_ky=1$. Thus $\lambda_{xy}=\delta_{xy}N_k(\bar{x})=\delta_{xy}N_k(x)$, so $D=D_k$. The last assertion follows from $D_ku=uD_k$.

(2) We have $T_k=(\xi_{k+2}^*\otimes id\otimes id)(id\otimes id\otimes\xi_{k+2})$. Indeed, this map sends $e_x\otimes e_y$ to the sum of the vectors $e_z\otimes e_t$, over the words $s_1\ldots s_kzt$ representing $1$, with $xys_1\ldots s_k=1$.

(3) Consider the following linear map, which belongs to $Hom(u,u^{\otimes k+1})$:
$$M=(id^{\otimes k+1}\otimes\xi_2^*)(\xi_{k+2}\otimes id)$$

This map sends $e_z$ to the sum of the vectors $e_{s_0}\otimes\ldots\otimes e_{s_k}$, over the words $s_0\ldots s_k$ representing $z$. Thus $M^*$ sends $e_{s_0}\otimes\ldots\otimes e_{s_k}$ to $e_{s_0\ldots s_k}$ when $s_0\ldots s_k\in S$, and to $0$ otherwise. Consider now the vector $\zeta_k\in V^{\otimes2k}$ which is the sum of the vectors $e_{s_1}\otimes\ldots\otimes e_{s_k}\otimes e_{\bar{s}_k}\otimes\ldots\otimes e_{\bar{s}_1}$, over all the indices $s_1,\ldots,s_k\in S$. This vector is obtained by nesting $k$ copies of $\xi_2$, so it is fixed by $u^{\otimes2k}$. We conclude that the map $(M^*\otimes M^*)(id\otimes\zeta_k\otimes id)$, which is an intertwiner, sends $e_x\otimes e_y$ to the sum of the vectors $e_z\otimes e_t$, with $z=xs_1\ldots s_k$ and $t=\bar{s}_k\ldots\bar{s}_1y$, over the words $s_1\ldots s_k$ for which these 2 elements belong to $S$. But then $zt=xy$, and given $z,t\in S$ with $zt=xy$, the number of choices for $s_1\ldots s_k$ is $N_k(x^{-1}z)$, so this map is $E_k$.

Finally, the matrices of $T_k,E_k$ with respect to the standard basis are symmetric, due to $N_k(g^{-1})=N_k(g)$, and this gives the last assertion.
\end{proof}

In terms of bi-labeled graphs, $D_k$ comes from a cycle of length $k+1$ containing the marked edge, and $T_k,E_k$ come from the square with boundary $1-x-xy-z-1$, to which we add a path of length $k$ joining $1$ and $xy$, respectively $x$ and $z$. More generally, we can use an interior point $v$, joined to the 4 vertices of this square by paths of lengths $a,b,c,d$. The corresponding intertwiner, constructed as above, is given by:
$$E_{abcd}(e_x\otimes e_y)=\sum_{zt=xy}\sum_vN_a(v)N_b(x^{-1}v)N_c((xy)^{-1}v)N_d(z^{-1}v)\,e_z\otimes e_t$$

All these operators are easy to compute, in practice. The program planar.py does this, for the free products of cyclic groups, and then checks if a given projection belongs to the algebra generated by the operators $E_{abcd}$, with $a,b,c,d$ small. We will use this as a numerical confirmation for some of our results below.

\section{Free products and regular trees}

We discuss here the free products. Assume that $\Gamma=\Gamma_1*\ldots*\Gamma_n$ is a free product of nontrivial groups, with generating set $S=S_1\sqcup\ldots\sqcup S_n$, with $S_i\subset\Gamma_i$ being a generating set as in Definition \ref{d11}. We write $t\sim s$ when $t,s\in S$ belong to the same $S_i$. The first question is that of comparing $G^+(\widehat{\Gamma})$ with the dual free product of the quantum groups $G^+(\widehat{\Gamma}_i)$, in the sense of Wang \cite{wan}, which is given by the free product of the corresponding algebras, with the fundamental representation being the block diagonal matrix $diag(u_i)$. The result here, which is essentially from \cite{gma}, is as follows:

\begin{proposition}\label{p21}
Let $\Gamma=\Gamma_1*\Gamma_2$, with generating set $S=S_1\sqcup S_2$.
\begin{enumerate}
\item The dual free product $G^+(\widehat{\Gamma}_1)\,\widehat{*}\,G^+(\widehat{\Gamma}_2)$ is the quantum subgroup of $G^+(\widehat{\Gamma})$ given by the relations $u_{ts}=0$, for $t\not\sim s$.

\item We have $G^+(\widehat{\Gamma})=G^+(\widehat{\Gamma}_1)\,\widehat{*}\,G^+(\widehat{\Gamma}_2)$ precisely when the projection onto the span of $S_1$ belongs to $End(u)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $A=C(G_1)*C(G_2)$, with $G_i=G^+(\widehat{\Gamma}_i)$, and with fundamental representations $u_i$.

(1) By Proposition \ref{p13} we have trace-preserving morphisms $\alpha_i:\mathbb C[\Gamma_i]\to\mathbb C[\Gamma_i]\otimes C(G_i)$, and since $\mathbb C[\Gamma]$ is the free product of the algebras $\mathbb C[\Gamma_i]$, these produce a morphism of $*$-algebras $\alpha:\mathbb C[\Gamma]\to\mathbb C[\Gamma]\otimes A$, given on $S$ by the matrix $diag(u_1,u_2)$. Now let $g=g_1\ldots g_k$ be an alternating product of nontrivial elements of $\Gamma_1,\Gamma_2$. Since $\alpha_i$ preserves the trace, each $\alpha(g_j)$ is a sum of terms of type $h\otimes a$, with $h\neq1$ in the same $\Gamma_i$ as $g_j$. Thus $\alpha(g)$ is a sum of terms of type $h_1\ldots h_k\otimes a$, with $h_1\ldots h_k$ alternating, and so different from $1$, and we conclude that $\alpha$ preserves the trace. By Proposition \ref{p13}, the matrix $diag(u_1,u_2)$ satisfies the relations defining $G^+(\widehat{\Gamma})$, so we have a quantum subgroup, contained in the one in the statement. Conversely, if the off-diagonal blocks of $u$ vanish, the projection $P_i$ onto the span of $S_i$ intertwines $u$, so the diagonal block $u_i$ fixes the vectors $P_i^{\otimes k}\xi_k$, which are the vectors $\xi_k$ of the pair $(\Gamma_i,S_i)$. This gives the inverse morphism.

(2) This is clear from (1), because the off-diagonal blocks of $u$ vanish precisely when the projection onto the span of $S_1$ intertwines $u$.
\end{proof}

By Proposition \ref{p15} (1), the condition in (2) is satisfied when the generators in $S_1$ can be distinguished from those in $S_2$ by counting walks. We will see that the inclusion in (1) can be proper. As a basic example, for the infinite dihedral group $\mathbb Z_2*\mathbb Z_2$, with its standard generators, the Cayley graph is the line, and all the edges look the same.

Let us discuss now the general free products $\Gamma=\Gamma_1*\ldots*\Gamma_n$, with $S=S_1\sqcup\ldots\sqcup S_n$. We let $W\subset V\otimes V$ be the span of the vectors $e_t\otimes e_s$ with $t\sim s$, and we write $t\sim i$ when $t\in S_i$. We denote by $N_k^i$ the number of words of length $k$ in the elements of $S_i$ representing $1$, that is, the number of closed walks of length $k$ on the Cayley graph of $\Gamma_i$. The following result will be our main tool:

\begin{proposition}\label{p22}
Let $u$ be the fundamental representation of a quantum subgroup $G\subset G^+(\widehat{\Gamma})$, with $\Gamma=\Gamma_1*\ldots*\Gamma_n$, such that the projection onto $W$ belongs to $End(u^{\otimes2})$. Then there is a magic matrix $q=(q_{ij})$ of size $n$, with entries in $C(G)$, such that:
\begin{enumerate}
\item $u_{ts}=q_{ij}u_{ts}=u_{ts}q_{ij}$, for any $t\sim i$ and $s\sim j$.

\item $\sum_{s\sim j}u_{ts}u_{rs}^*=\delta_{tr}q_{ij}$ for $t,r\sim i$, and $\sum_{t\sim i}u_{ts}^*u_{tr}=\delta_{sr}q_{ij}$ for $s,r\sim j$.

\item $\sum_{x_1\ldots x_k=1}u_{x_1y_1}\ldots u_{x_ky_k}=\delta_{y_1\ldots y_k,1}q_{ij}$ for any $y_1,\ldots,y_k\sim j$, with the sum being over the elements $x_1,\ldots,x_k\sim i$ whose product is $1$.

\item $q_{ij}=0$, unless $|S_i|=|S_j|$ and $N_k^i=N_k^j$ for any $k$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\Pi$ be the projection onto $W$. Since $\Pi$ is diagonal, our assumption means:
$$u_{ts}u_{t's'}=0\quad\mbox{unless}\quad(t\sim t'\iff s\sim s')$$

Let $\eta_i=\sum_{x\sim i}e_x\otimes e_{\bar{x}}$, so that $\xi_2=\sum_i\eta_i$. The vector $(id\otimes\Pi\otimes id)(\xi_2\otimes\xi_2)=\sum_i\eta_i\otimes\eta_i$ is fixed by $u^{\otimes4}$, so by Frobenius duality, the map $\sum_i\eta_i\eta_i^*$ belongs to $End(u^{\otimes2})$. Thus the span of the vectors $\eta_i$ is invariant, so we can write $u^{\otimes2}(\eta_j\otimes1)=\sum_i\eta_i\otimes q_{ij}$ and $(\eta_i^*\otimes1)u^{\otimes2}=\sum_j\eta_j^*\otimes p_{ij}$, with $|S_i|q_{ij}=|S_j|p_{ij}$. By identifying the coefficients, and using $u_{ts}^*=u_{\bar{t}\bar{s}}$, we obtain the following formulae, the second one for $s,r\sim j$, after replacing the indices by their inverses:
$$\sum_{s\sim j}u_{ts}u_{rs}^*=\delta_{tr}q_{i(t)j}\quad,\quad\sum_{t\sim i}u_{ts}^*u_{tr}=\delta_{sr}p_{ij}$$

Here $i(t)$ is the index of the free factor containing $t$, and the first formula holds for any $t,r$, the left term vanishing when $t\not\sim r$. We conclude that the elements $q_{ij},p_{ij}$ are positive, and that we have $\sum_jq_{ij}=1$ and $\sum_ip_{ij}=1$, by the unitarity of $u$. Moreover, for $j\neq j'$ we have $q_{ij}q_{ij'}=0$, because the products $u_{ts}^*u_{ts'}=u_{\bar{t}\bar{s}}u_{ts'}$ vanish for $s\not\sim s'$, and for $i\neq i'$ we have $p_{ij}p_{i'j}=0$, because the products $u_{ts}u_{t's}^*=u_{ts}u_{\bar{t}'\bar{s}}$ vanish for $t\not\sim t'$. Thus the elements $q_{ij}$ with $i$ fixed are positive, pairwise orthogonal, and sum up to $1$, so they are projections, and the same holds for the elements $p_{ij}$ with $j$ fixed. Now since $|S_i|q_{ij}=|S_j|p_{ij}$, we have $q_{ij}=p_{ij}$, and this element vanishes unless $|S_i|=|S_j|$. Thus $q$ is a magic matrix, and we have (2). The inequalities $u_{ts}u_{ts}^*\leq q_{ij}$ and $u_{ts}^*u_{ts}\leq q_{ij}$, coming from (2), give (1).

Regarding (3), the projection onto the span of the vectors $e_{s_1}\otimes\ldots\otimes e_{s_k}$ with $s_1\sim\ldots\sim s_k$ belongs to $End(u^{\otimes k})$, so the sum of the vectors $\xi_k$ of the groups $\Gamma_i$ is fixed by $u^{\otimes k}$. This means that the elements $R_{ij}(y)$ on the left in (3) satisfy $\sum_iR_{ij}(y)=\delta_{y_1\ldots y_k,1}$, and since $R_{ij}(y)=q_{ij}R_{ij}(y)$, by multiplying by $q_{ij}$ we obtain (3).

Finally, assume $q_{ij}\neq0$, and consider the matrix $v=(u_{ts})$ with $t\sim i$, $s\sim j$, over the algebra $q_{ij}C(G)q_{ij}$. By (2) this matrix is unitary, and so are its tensor powers, and (3) reads $(\xi_k^*\otimes1)v^{\otimes k}=\xi_k^*\otimes q_{ij}$, with the vectors $\xi_k$ of $\Gamma_i$ and $\Gamma_j$ on the left and on the right. By multiplying this formula by its adjoint we obtain $N_k^iq_{ij}=N_k^jq_{ij}$, which gives (4).
\end{proof}

In other words, the quantum group $G$ permutes the free factors, via the magic matrix $q$, and the block of $u$ relating the factors $i,j$ is a quantum isomorphism between the duals of $\Gamma_j$ and $\Gamma_i$, over the projection $q_{ij}$. Conversely, the above relations are all that is needed:

\begin{theorem}\label{t23}
Let $\Gamma=\Gamma_1*\ldots*\Gamma_n$, with generating set $S=S_1\sqcup\ldots\sqcup S_n$, and let $G\subset G^+(\widehat{\Gamma})$ be the quantum subgroup obtained by assuming that the projection onto $W$ belongs to $End(u^{\otimes2})$. Then $C(G)$ is the universal $C^*$-algebra generated by the entries of a magic matrix $q=(q_{ij})$ of size $n$, and by variables $u_{ts}$ with $t,s\in S$, with the relations $(1,2,3)$ in Proposition \ref{p22}.
\end{theorem}

\begin{proof}
Let $A$ be the universal $C^*$-algebra in the statement, which exists, because by (2) its generators have norm $\leq1$. By Proposition \ref{p22} we have a morphism $A\to C(G)$, mapping generators to generators, and we must construct its inverse. So, consider the matrix $u=(u_{ts})$ over $A$. For $t\sim i$, $r\sim i'$ and $s\sim j$ we have $u_{ts}u_{rs}^*=u_{ts}q_{ij}q_{i'j}u_{rs}^*$, by (1), and this vanishes when $i\neq i'$. Together with (2), this gives $uu^*=1$, and $u^*u=1$ follows in the same way. Similarly, the products $u_{ts}u_{t's'}$ vanish unless $(t\sim t'\iff s\sim s')$, so the projection onto $W$ commutes with $u^{\otimes2}$. Also, by summing the formulae (3) at $k=2$ over $i$, we obtain, for any $y_1,y_2\in S$:
$$\sum_xu_{xy_1}u_{\bar{x}y_2}=\delta_{y_1y_2,1}$$

Thus the matrix $w_{yx}=u_{\bar{x}\bar{y}}$ is a left inverse of $u$, so $w=u^*$, and we obtain $u_{ts}^*=u_{\bar{t}\bar{s}}$. Consider now the elements $X_s=\sum_tt\otimes u_{ts}$ of the algebra $\mathbb C[\Gamma]\otimes A$, which satisfy $X_s^*=X_{\bar{s}}$. Given a word $y_1\ldots y_k$ in the elements of $S_j$, representing an element $g\in\Gamma_j$, the relations (1) give the following formula, with the second sum being over $x_1,\ldots,x_k\sim i$:
$$X_{y_1}\ldots X_{y_k}=\sum_i\sum_xx_1\ldots x_k\otimes u_{x_1y_1}\ldots u_{x_ky_k}$$

By (3), the component on $1\otimes A$ of the term with index $i$ is $\delta_{g1}q_{ij}$, and these components sum up to $\delta_{g1}$. As in the proof of Proposition \ref{p13}, this shows that the above element depends only on $g$, so we have representations of the groups $\Gamma_j$, and then a morphism of $*$-algebras $\alpha:\mathbb C[\Gamma]\to\mathbb C[\Gamma]\otimes A$, with $\alpha(s)=X_s$. Moreover, for $g\in\Gamma_j-\{1\}$ we have $\alpha(g)=\sum_iZ_i$, with $Z_i$ being a sum of terms of type $h\otimes a$, with $h\in\Gamma_i-\{1\}$ and $a\in q_{ij}Aq_{ij}$.

Now let $g=g_1\ldots g_m$ be an alternating product of nontrivial elements, with $g_l\in\Gamma_{j_l}$. When expanding the product of the elements $\alpha(g_l)$, the terms having the same index $i$ at 2 consecutive positions vanish, because $q_{ij_l}q_{ij_{l+1}}=0$, and the remaining terms are of type $h_1\ldots h_m\otimes a$, with $h_1\ldots h_m$ being an alternating product of nontrivial elements, which is different from $1$. Thus $\alpha$ preserves the trace, and by Proposition \ref{p13} the matrix $u$ satisfies the relations defining $G^+(\widehat{\Gamma})$. Since the projection onto $W$ commutes with $u^{\otimes2}$, we obtain a morphism $C(G)\to A$, which is the desired inverse, the entries of $q$ being recovered from those of $u$, via (2).
\end{proof}

The quantum group $G$ in the above result is the one constructed in \cite{bs3}, as the universal quantum group acting on the dual of $\Gamma$ by preserving both the word length and the block length, with the block length of an alternating product $g_1\ldots g_m$ of nontrivial elements of the free factors being $m$. Indeed, the above proof shows that the action of $G$ preserves the block length. Conversely, an action preserving both lengths leaves invariant the span of the elements $ts$ with $t\not\sim s$, and so the space $W^\perp\oplus K$, with $K\subset W$ being the kernel of the multiplication map $e_t\otimes e_s\to ts$, which is invariant too. Thus $W^\perp$ is invariant.

In order to understand when the free factors are mixed, let us say that the duals of 2 pairs $(\Gamma,S)$ and $(\Gamma',S')$ are quantum isomorphic when there is a unitary matrix $v=(v_{ts})$ with $t\in S$, $s\in S'$, having entries in a nonzero unital $C^*$-algebra $B$, such that $(\xi_k^*\otimes1)v^{\otimes k}=\xi_k'^*\otimes1$ for any $k$, with the vectors $\xi_k,\xi_k'$ of the 2 pairs on the left and on the right. As in the above proof, we have then $v_{ts}^*=v_{\bar{t}\bar{s}}$, and by using this, we see that the matrix $(v_{ts}^*)$ with $s\in S'$, $t\in S$, over the opposite algebra, satisfies the same conditions, so the relation is symmetric. We have:

\begin{proposition}\label{p24}
In the context of Theorem \ref{t23}, we have $q_{ij}\neq0$ precisely when the duals of $(\Gamma_i,S_i)$ and $(\Gamma_j,S_j)$ are quantum isomorphic. This is the case when the Cayley graphs of these $2$ pairs are isomorphic.
\end{proposition}

\begin{proof}
If $q_{ij}\neq0$, the matrix formed by the elements $u_{ts}$ with $t\sim i$, $s\sim j$, over the algebra $q_{ij}C(G)q_{ij}$, is as needed, by Proposition \ref{p22}. Conversely, let $v$ be as above, over an algebra $B$, for the pairs $i,j$, and let $v'$ be the corresponding matrix for the pairs $j,i$, over $B^{op}$. Let $q$ be the permutation matrix of the transposition exchanging $i,j$, and consider the matrix $u$ having as blocks $v\otimes1\otimes1$ and $1\otimes v'\otimes1$ at the positions $ij$ and $ji$, the matrices $1\otimes1\otimes diag(s)$, with $s\in S_l$, at the positions $ll$ with $l\neq i,j$, and $0$ elsewhere, over the algebra $B\otimes B^{op}\otimes C^*(\Gamma)$. These matrices satisfy the relations in Proposition \ref{p22}, so they define a representation of the algebra $C(G)$ from Theorem \ref{t23}, mapping $q_{ij}\to1$, and so $q_{ij}\neq0$. Finally, if the Cayley graphs are isomorphic then, by Proposition \ref{p12} (2), the 2 quantum isometry groups come from fiber functors on the same tensor category, namely the planar category of the graph, with the vectors $\xi_k$ corresponding to each other. But the linking algebra of 2 such fiber functors is nonzero, see \cite{bdv}, and its generating matrix $v$ is as needed.
\end{proof}

In the case of the free powers, the above results lead to the free wreath products. We recall from \cite{bi3} that the free wreath product of a compact quantum group $G$, with fundamental representation $v$, by the quantum permutation group $S_n^+$ of Wang \cite{wa2}, with magic matrix $q$, is constructed as follows:
$$C(G\wr_*S_n^+)=\left(C(G)^{*n}*C(S_n^+)\right)\Big/\left<[v^{(i)}_{xy},q_{ij}]=0\right>$$

Here $v^{(i)}$ is the copy of $v$ in the $i$-th free factor, and the fundamental representation is the matrix $w_{ix,jy}=v^{(i)}_{xy}q_{ij}$. See \cite{fpi,lta} for the general theory. Consider now a free power $\Gamma=\Lambda^{*n}$, with the generating set $S$ formed by the $n$ copies of a generating set $S_\Lambda$ of $\Lambda$. We denote by $ix$ the generator $x\in S_\Lambda$ of the $i$-th copy of $\Lambda$. We have the following result:

\begin{theorem}\label{t25}
Let $\Gamma=\Lambda^{*n}$, with the above generating set.
\begin{enumerate}
\item The free wreath product $G^+(\widehat{\Lambda})\wr_*S_n^+$ is the quantum subgroup of $G^+(\widehat{\Gamma})$ obtained by assuming that the projection onto $W$ belongs to $End(u^{\otimes2})$.

\item We have $G^+(\widehat{\Gamma})=G^+(\widehat{\Lambda})\wr_*S_n^+$ precisely when the projection onto $W$ belongs to $End(u^{\otimes2})$, with $u$ being the fundamental representation of $G^+(\widehat{\Gamma})$.
\end{enumerate}
\end{theorem}

\begin{proof}
It is enough to prove (1), and by Theorem \ref{t23}, we must show that the algebra of the free wreath product coincides with the universal algebra $A$ found there. In one sense, the elements $w_{ix,jy}=v^{(i)}_{xy}q_{ij}$ satisfy, together with $q$, the relations in Proposition \ref{p22}. Indeed, (1) is clear, (2) follows from the fact that $v^{(i)}$ is unitary, and commutes with $q_{ij}$, and (3) follows from the fact that $v^{(i)}$ satisfies the relations defining $G^+(\widehat{\Lambda})$. Conversely, consider inside $A$ the matrices $v^{(i)}_{xy}=\sum_ju_{ix,jy}$. By (1) their entries satisfy $v^{(i)}_{xy}q_{ij}=q_{ij}v^{(i)}_{xy}=u_{ix,jy}$, and by using this, (2) shows that each $v^{(i)}$ is unitary. Also, the coefficients of the matrix $(\xi_k^*\otimes1)(v^{(i)})^{\otimes k}$ are the sums over $j$ of the elements in (3), the other terms vanishing, so this matrix equals $\xi_k^*\otimes1$. Thus $v^{(i)}$ satisfies the relations defining $G^+(\widehat{\Lambda})$, and we obtain a morphism from the algebra of the free wreath product to $A$, mapping $w\to u$, which is inverse to the previous one.
\end{proof}

As an illustration, at $\Lambda=\mathbb Z_2$ the space $W$ is spanned by the vectors $e_x\otimes e_x$, and the condition in (1) reads $u_{ts}u_{t's'}=0$ when $t=t'$, $s\neq s'$, or when $t\neq t'$, $s=s'$. These are the cubic relations defining the hyperoctahedral quantum group, so we recover the formula $H_n^+=\mathbb Z_2\wr_*S_n^+$ from \cite{bi3}, and the equality $G^+(\widehat{\mathbb Z}_2^{*n})=H_n^+$ follows from Theorem \ref{t26} below. In general, the projection onto $W$ can be searched for inside the algebra generated by the operators from Proposition \ref{p15}. We will see in section 3 that this works, in the absence of cut vertices.

Let us discuss now the case where the Cayley graph is a tree. The quantum groups that we will obtain belong to the 2-parameter series $H_{nm}^+$ constructed in \cite{bs1}, in connection with the free groups. Our result here is as follows:

\begin{theorem}\label{t26}
Let $\Gamma=F_n*\mathbb Z_2^{*m}$, with $S$ consisting of the standard generators of $F_n$, of their inverses, and of the standard generators of $\mathbb Z_2^{*m}$, and let $N=2n+m$.
\begin{enumerate}
\item $G^+(\widehat{\Gamma})$ is the quantum group $H_{nm}^+\subset U_N^+$ from \cite{bs1}, which is the universal one whose standard coordinates $u_{ts}$ are partial isometries, satisfying $u_{ts}^*=u_{\bar{t}\bar{s}}$.

\item The quantum groups $H_{nm}^+$ with $2n+m=N$ are pairwise monoidally equivalent, and pairwise not isomorphic. Their common tensor category is the planar category of the $N$-regular tree $T_N$, which is given by the noncrossing partitions with blocks of even size.

\item The pairs $(\Gamma,S)$ as above are the only ones whose Cayley graph is a tree.
\end{enumerate}
\end{theorem}

\begin{proof}
We use the fact that the group $\Gamma$ is presented by the relations $s\bar{s}=1$, with $s\in S$, so that any element has a unique reduced form $s_1\ldots s_k$, with $s_{i+1}\neq\bar{s}_i$ for any $i$.

(1) Let $u$ be the fundamental representation of $G^+(\widehat{\Gamma})$. By Proposition \ref{p13} we have $u_{ts}^*=u_{\bar{t}\bar{s}}$, and a morphism $\alpha$, which satisfies $\alpha(s)\alpha(\bar{s})=1$. Thus, we have:
$$\sum_{t,r}tr\otimes u_{ts}u_{r\bar{s}}=1\otimes1$$

Since the elements $tr$ with $r\neq\bar{t}$ are distinct reduced words of length 2, we obtain $u_{ts}u_{r\bar{s}}=0$ for $r\neq\bar{t}$, that is, $u_{ts}u_{rs}^*=0$ for $t\neq r$. Together with $\sum_ru_{rs}^*u_{rs}=1$, which comes from the unitarity of $u$, this gives $u_{ts}=u_{ts}u_{ts}^*u_{ts}$, so the entries of $u$ are partial isometries.

Conversely, let $u$ be a unitary matrix whose entries are partial isometries, satisfying $u_{ts}^*=u_{\bar{t}\bar{s}}$. The projections $u_{rs}^*u_{rs}$ with $s$ fixed sum up to 1, so they are pairwise orthogonal, and similarly for the projections $u_{ts}u_{ts}^*$ with $t$ fixed. We conclude that:
$$u_{ts}u_{rs}^*=0\ \ (t\neq r)\quad,\quad u_{ts}^*u_{tr}=0\ \ (s\neq r)$$

In terms of products of 2 entries of $u$, these relations show that $u_{ts}u_{t's'}=0$ when $s'=\bar{s}$, $t'\neq\bar{t}$, or when $t'=\bar{t}$, $s'\neq\bar{s}$. Now let $X_s=\sum_tt\otimes u_{ts}$. We have $X_s^*=X_{\bar{s}}$, and $X_sX_{\bar{s}}=\sum_t1\otimes u_{ts}u_{ts}^*=1$, the matrix $\bar{u}$ being unitary too. Thus, by the above presentation of $\Gamma$ we obtain a morphism of $*$-algebras $\alpha$, as in Proposition \ref{p13}. If $g\neq1$ has reduced form $s_1\ldots s_k$, then in the formula
$$\alpha(g)=\sum_{t_1\ldots t_k}t_1\ldots t_k\otimes u_{t_1s_1}\ldots u_{t_ks_k}$$
the nonzero terms have $t_{i+1}\neq\bar{t}_i$ for any $i$, so the words $t_1\ldots t_k$ are reduced, and different from $1$. Thus $\alpha$ preserves the trace, and Proposition \ref{p13} applies. The quantum group that we obtain is the one constructed in \cite{bs1}, where the same conditions are written in terms of an index set having $n$ pairs of indices exchanged by an involution, and $m$ fixed indices.

(2) The Cayley graph of $\Gamma$ is the $N$-regular tree $T_N$, each vertex having $2n+m$ neighbors, and there being no cycles, by the uniqueness of the reduced forms. Thus, by Proposition \ref{p12} (2), the tensor category of $H_{nm}^+$ is the planar category of $T_N$, with the fiber functor depending on $n,m$. The description in terms of noncrossing partitions with blocks of even size is from \cite{bs1}, the case $n=0$ being that of the hyperoctahedral quantum group $H_{0N}^+=H_N^+$. Finally, the classical version of $H_{nm}^+$ is $(\mathbb T^n\rtimes H_n)\times H_m$, by \cite{bs1}, and has dimension $n$, so these quantum groups are pairwise not isomorphic.

(3) If the Cayley graph of $(\Gamma,S)$ is a tree, then any word in the generators representing $1$ must contain 2 consecutive letters of type $s\bar{s}$, the corresponding walk being closed. Thus $\Gamma$ is presented by the relations $s\bar{s}=1$, and so is as in the statement, with $m$ being the number of generators of order 2.
\end{proof}

At $m=0$ the above result is the computation of the quantum isometry group of the dual of the free group, from \cite{bs1}, see also \cite{bhs}, and at $n=0$ we obtain $G^+(\widehat{\mathbb Z}_2^{*m})=H_m^+$, from \cite{bs2}. The monoidal equivalence between $H_{n0}^+$ and $H_{2n}^+$ was pointed out in \cite{rva}. Observe that Proposition \ref{p21} (2) does not apply to the decomposition $\Gamma=F_n*\mathbb Z_2^{*m}$, the fundamental representation of $H_{nm}^+$ being irreducible, and the inclusion $H_{n0}^+\,\widehat{*}\,H_{0m}^+\subset H_{nm}^+$ is proper, see \cite{bs1}. In terms of walks, this is because the tree $T_N$ is edge-transitive, so there is no way of distinguishing the generators.

Let us discuss now the free wreath products. At $n=0$ we have $H_m^+=\mathbb Z_2\wr_*S_m^+$, as explained after Theorem \ref{t25}. At $m=0$ the situation is different. The tree $T_{2n}$ being transitive on the paths of length 2, the pairs of generators belonging to the same copy of $\mathbb Z$ cannot be distinguished from the other pairs by counting walks, and the inclusion in Theorem \ref{t25} is proper at $n\geq2$, see \cite{bs2}. More precisely, we have the following result, which is essentially from \cite{ma2}:

\begin{theorem}\label{t27}
The quantum subgroup $K_n\subset H_{n0}^+$ obtained by assuming that the standard coordinates $u_{ts}$ are normal is the free wreath product $O_2\wr_*S_n^+$.
\end{theorem}

\begin{proof}
We have $G^+(\widehat{\mathbb Z})=O_2$, by Proposition \ref{p14}, with the standard coordinates of $O_2$, with respect to the basis $g,g^{-1}$, being normal partial isometries. Thus the coordinates $v^{(i)}_{xy}q_{ij}$ of the free wreath product $O_2\wr_*S_n^+\subset H_{n0}^+$ are normal too, and so $O_2\wr_*S_n^+\subset K_n$.

Conversely, let $u$ be the fundamental representation of $K_n$. The elements $p_{ts}=u_{ts}u_{ts}^*=u_{ts}^*u_{ts}$ are projections, which sum up to $1$ on each row and column, by the unitarity of $u$, so they form a magic matrix. Moreover, from $u_{ts}^*=u_{\bar{t}\bar{s}}$ we obtain $p_{\bar{t}\bar{s}}=p_{ts}$. Now consider a product of type $u_{ts}u_{t's'}=u_{ts}p_{ts}p_{t's'}u_{t's'}$. If $s'\in\{s,\bar{s}\}$ and $t'\notin\{t,\bar{t}\}$, then $p_{t's'}$ equals $p_{t's}$ or $p_{\bar{t}'s}$, which are both orthogonal to $p_{ts}$, so the product vanishes, and the same happens when $t'\in\{t,\bar{t}\}$ and $s'\notin\{s,\bar{s}\}$. Thus the projection onto the space $W$ from Theorem \ref{t25} belongs to $End(u^{\otimes2})$, and so $K_n\subset O_2\wr_*S_n^+$, by Theorem \ref{t25} (1).
\end{proof}

The quantum group $K_n$ was introduced in \cite{bs2}, as the representation theory limit of the quantum isometry groups of the duals of $\mathbb Z_s^{*n}$, with $s\to\infty$, and was shown in \cite{bs3} to be the universal quantum group acting on the dual of $F_n$ by preserving both the word length and the block length, in agreement with the above. We will come back to this, with an explanation for this phenomenon, in section 4 below.

\section{Bridges, blocks, free wreath products}

We discuss now the relation with the block structure of the Cayley graph. We recall that the blocks of a connected graph are its maximal connected subgraphs having no cut vertices, with the bridges being the blocks having 2 vertices, and that the blocks are arranged in a tree-like fashion. For the finite graphs, Freslon, Meunier and Pournajafi proved in \cite{fmp} that this structure is preserved by the quantum isomorphisms: any 2 quantum isomorphic graphs have isomorphic block trees, with the corresponding blocks being quantum isomorphic. The key tool there is the fact, going back to Fulton \cite{ful}, that a magic matrix intertwining the adjacency matrices preserves the numbers of walks between the pairs of vertices. This leads to formulae for the quantum automorphism groups of the finite graphs, in terms of those of the blocks, by using free products and free wreath products, see \cite{dfk,dkr,fm2,meu}.

Our aim in this section is to establish the analogues of these results for the group duals. With respect to the graph setting, there are 3 differences. First, the fundamental representation is no longer magic, being indexed by the generators, and not by the vertices. Second, the Cayley graph is in general infinite. And third, the bridges can come either from generators of order $2$, or from generators of infinite order, and it is this latter phenomenon which will lead to the quantum groups $H_{nm}^+$ from section 2.

So, let us go back to the general case, where $\Gamma$ is a discrete group, with a finite generating set $S=S^{-1}$ not containing $1$, and with Cayley graph $X$. We recall that a bridge of $X$ is an edge whose removal disconnects $X$. Since $\Gamma$ acts on $X$ by automorphisms, the edge $g-gs$ is a bridge precisely when the edge $1-s$ is a bridge, and in this case we say that the generator $s\in S$ is a bridge. If $s$ is a bridge, then so is $\bar{s}$. In order to count walks, it is convenient to use generating series. For $g\in\Gamma$, we set:
$$N_g=\sum_{k\geq0}N_k(g)z^k$$

Here, and in what follows, all the series that we use are formal power series in the variable $z$, with integer coefficients, the operations on them being the usual ones. By the results in section 1, the coefficients of the series $N_s$ with $s\in S$ are the diagonal entries of the intertwiners $D_k\in End(u)$. We call walk profile of $s$ the series $N_s$. Observe that we have $N_{\bar{s}}=N_s$, and that the walk profile is invariant under the automorphisms of the graph $X$ which fix the vertex $1$. The key observation is that the bridges are recognized by their walk profile:

\begin{proposition}\label{p31}
For any generator $s\in S$ we have a formula of type
$$N_s=z(N_1^2-N_s^2)+B_sN_1$$
with $B_s$ being a series with coefficients in $\mathbb N$, which vanishes precisely when $s$ is a bridge. Thus all the bridges have the same walk profile, and the walk profile of a generator which is not a bridge is different from it.
\end{proposition}

\begin{proof}
Let $F_s$ be the series counting the walks from $1$ to $s$ which visit $s$ only at the end. By cutting an arbitrary walk from $1$ to $s$ at its first visit to $s$, and using the fact that the closed walks at $s$ are counted by $N_1$, by translation, we obtain $N_s=F_sN_1$. Consider now the closed walks at $1$. Those which avoid $s$ are counted by a certain series $C_s$, and those which visit $s$ decompose, at the first visit to $s$, as a walk counted by $F_s$, followed by a walk from $s$ to $1$. Since the walks from $s$ to $1$ are counted by $N_{\bar{s}}=N_s$, we obtain:
$$N_1=C_s+F_sN_s$$

Let us go back now to the walks counted by $F_s$. Those whose last step is the edge $1-s$ consist of a closed walk at $1$ avoiding $s$, followed by this step, and are counted by $zC_s$. Let $B_s$ be the series counting the other ones, which arrive at $s$ from a vertex different from $1$. Then $F_s=zC_s+B_s$, and by multiplying by $N_1$ and using the above formulae, we obtain:
$$N_s=z(N_1-F_sN_s)N_1+B_sN_1=z(N_1^2-N_s^2)+B_sN_1$$

If $s$ is a bridge then $B_s=0$, because a walk counted by $B_s$ joins $1$ and $s$ without using the edge $1-s$. Conversely, if $s$ is not a bridge, there is a walk from $1$ to $s$ which does not use the edge $1-s$, and by cutting it at its first visit to $s$ we obtain a walk counted by $B_s$. Finally, the equation $N=z(N_1^2-N^2)$ has a unique solution, its coefficients being determined by recurrence, so all the bridges have the same walk profile, and since $N_1\neq0$, the walk profile of a generator which is not a bridge does not satisfy this equation.
\end{proof}

The above formula, and the formula in Proposition \ref{p33} below, can be checked on a computer, with the program bridges.py, which computes the series involved, for various free products of cyclic groups. We can now state and prove our first main result, which is Theorem A:

\begin{theorem}\label{t32}
Let $S_0\subset S$ be the set of the generators which are bridges, and let $\Gamma_0,\Gamma'\subset\Gamma$ be the subgroups generated by $S_0$ and by $S-S_0$.
\begin{enumerate}
\item We have $\Gamma=\Gamma_0*\Gamma'$, and $\Gamma_0$ is a group of type $F_n*\mathbb Z_2^{*m}$, with $S_0$ consisting of its standard generators, and of their inverses.

\item The projection onto the span of $S_0$ belongs to $End(u)$.

\item We have $G^+(\widehat{\Gamma})=H_{nm}^+\,\widehat{*}\,G^+(\widehat{\Gamma}')$, with $H_{nm}^+$ being the quantum group from Theorem \ref{t26}.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) This is standard. Consider the graph obtained from $X$ by removing all the bridges. The connected component of $1$ is the Cayley graph of $\Gamma'$, and by contracting each connected component to a point we obtain a tree, whose edges are the bridges. The group $\Gamma$ acts on this tree, transitively on the vertices, with the stabilizer of the base vertex being $\Gamma'$, and with the stabilizers of the edges being trivial, apart from the edge inversions coming from the bridges of order $2$. The result follows then from the Bass-Serre theory \cite{ser}.

(2) This follows from Proposition \ref{p31}, the projection in the statement being a spectral projection of the commuting family of operators $D_k\in End(u)$ from Proposition \ref{p15}.

(3) This follows from (1,2), and from Proposition \ref{p21} (2) and Theorem \ref{t26} (1).
\end{proof}

As a first illustration, when all the generators are bridges we recover Theorem \ref{t26}. Also, for the free products of cyclic groups, with their standard generators, the bridges are the generators of order $2$ and $\infty$, the other generators belonging to polygons. Thus, we obtain the splitting of the part coming from the orders $2,\infty$, which cannot be decomposed further, and this clarifies the situation in \cite{gma}, where the case where both orders are present was left open. We will come back to this in section 4.

Observe that the above result reduces the computation of the quantum isometry groups to the case where the Cayley graph is bridgeless. In terms of quantum automorphism groups of graphs, in the sense of \cite{rva}, the conclusion is that the bridges of a vertex-transitive graph are not mixed with the other edges, a fact which is of course elementary, and which for the finite graphs is contained in the results in \cite{fmp}.

Let us discuss now the free products $\Gamma=\Gamma_1*\ldots*\Gamma_n$, with generating set $S=S_1\sqcup\ldots\sqcup S_n$, under the assumption that the Cayley graphs $X_i$ of the pairs $(\Gamma_i,S_i)$ have no cut vertices, in the sense that the graph obtained from $X_i$ by removing any vertex is connected. The Cayley graph of $\Gamma$ is then a tree of copies of the graphs $X_i$, which are its blocks, with each vertex belonging to one copy of each $X_i$. We use the notations from section 2, and from the above. Here is the key fact:

\begin{proposition}\label{p33}
For $x,y\in S$ we have a formula of type
$$N_{xy}=\frac{N_xN_y}{N_1}+A_{xy}$$
with $A_{xy}$ being the series counting the walks from $1$ to $xy$ which avoid $x$.
\begin{enumerate}
\item If $x\not\sim y$ then $A_{xy}=0$, and $xy$ has a unique decomposition as a product of $2$ generators.

\item If $x\sim y$ then $A_{xy}\neq0$.
\end{enumerate}
\end{proposition}

\begin{proof}
With the notations from the proof of Proposition \ref{p31}, the walks from $1$ to $xy$ which visit $x$ decompose, at the first visit to $x$, as a walk counted by $F_x$, followed by a walk from $x$ to $xy$, and so are counted by $F_xN_y$. Since $F_x=N_x/N_1$, this gives the formula.

(1) If $x\in\Gamma_i$ and $y\in\Gamma_j$ with $i\neq j$, then $x$ is a cut vertex of the Cayley graph of $\Gamma$, which separates $1$ and $xy$, by the normal form in the free product. Thus $A_{xy}=0$, and the uniqueness of the decomposition follows from the normal form too.

(2) If $xy=1$ then $A_{xy}$ contains the empty walk. If $x,y\in\Gamma_i$ and $xy\neq1$, then $1,x,xy$ are distinct vertices of the copy of $X_i$ passing through $1$, and since $X_i$ has no cut vertices, there is a walk from $1$ to $xy$ avoiding $x$. Thus $A_{xy}\neq0$ in both cases.
\end{proof}

We can now prove that the pairs of generators belonging to the same free factor are recognized by the walk counts. The result, in terms of the space $W$ from section 2, spanned by the vectors $e_x\otimes e_y$ with $x\sim y$, is as follows:

\begin{theorem}\label{t34}
Let $\Gamma=\Gamma_1*\ldots*\Gamma_n$, with the Cayley graphs of the pairs $(\Gamma_i,S_i)$ having no cut vertices. Then the projection onto $W$ belongs to $End(u^{\otimes2})$, with $u$ being the fundamental representation of $G^+(\widehat{\Gamma})$.
\end{theorem}

\begin{proof}
We can assume $|S|\geq2$. Consider the operators $D_k\otimes1$, $1\otimes D_k$ and $T_k$ from Proposition \ref{p15}, which are self-adjoint elements of $End(u^{\otimes2})$. The operators $D_k\otimes1$ and $1\otimes D_k$ are diagonal, and with $\omega_h=\sum_{zt=h}e_z\otimes e_t$, for $h\in\Gamma$, we have:
$$T_k=\sum_hN_k(h)\omega_h\omega_h^*$$

By Proposition \ref{p33} (1), if $x\not\sim y$ then $e_x\otimes e_y=\omega_{xy}$ is a joint eigenvector of all these operators, with eigenvalues given by the coefficients of the series $N_x$, $N_y$ and $N_xN_y/N_1$. Let $E$ be the corresponding joint eigenspace. The projection onto $E$ belongs to $End(u^{\otimes2})$, which is a finite dimensional $C^*$-algebra, and since the joint eigenspaces of a family of self-adjoint operators are pairwise orthogonal, it is enough to prove that $E\subset W^\perp$.

Since the spaces $W,W^\perp$ are invariant under our operators, it is enough to prove that $E\cap W=\{0\}$. So, let $w\in E\cap W$. The eigenvalue of $T_2$ is the coefficient of $z^2$ of the series $N_xN_y/N_1$, which is $1$, so $w=T_2w$ belongs to the span of the vectors $\omega_h$, which are pairwise orthogonal. Thus $w=\sum_hd_h\omega_h$, the sum being over elements $h=x'y'$ with $x'\sim y'$. Assume that we have $d_h\neq0$, for some $h$. Since $||\omega_h||^2=N_2(h)$, the eigenvalue equations for $T_k$ give:
$$N_2(h)N_h=\frac{N_xN_y}{N_1}$$

By looking at the coefficient of $z^2$ we obtain $N_2(h)=1$, so $h\neq1$, and $h$ has a unique decomposition $h=x'y'$, with $x'\sim y'$. Since the coefficient of $w$ at $e_{x'}\otimes e_{y'}$ is nonzero, the eigenvalue equations for the diagonal operators give $N_{x'}=N_x$ and $N_{y'}=N_y$, and we obtain $N_{x'y'}=N_{x'}N_{y'}/N_1$, which contradicts Proposition \ref{p33} (2). Thus $w=0$, as desired.
\end{proof}

In terms of the quantum groups from \cite{bs3}, discussed after Theorem \ref{t23}, the above result states that, in the absence of cut vertices, a quantum isometry of the dual of a free product automatically preserves the block length. The above result can be checked on a computer, for small free products of finite groups, not necessarily cyclic. The program blocks.py does this, for various groups given by permutations, such as the Klein group, the symmetric group $S_3$ and the quaternion group, with several generating sets, by constructing the operators used in the above proof, and by checking that the projection onto $W$ belongs to the algebra that they generate. By combining now the above result with the results from section 2, we are led to the following statement:

\begin{theorem}\label{t35}
Let $\Gamma=\Gamma_1*\ldots*\Gamma_n$, with the Cayley graphs $X_i$ of the pairs $(\Gamma_i,S_i)$ having no cut vertices.
\begin{enumerate}
\item $C(G^+(\widehat{\Gamma}))$ is the universal $C^*$-algebra from Theorem \ref{t23}, generated by the entries of a magic matrix $q=(q_{ij})$, and by variables $u_{ts}$, with the relations in Proposition \ref{p22}.

\item We have $q_{ij}\neq0$ precisely when the duals of $(\Gamma_i,S_i)$ and $(\Gamma_j,S_j)$ are quantum isomorphic. This is the case when the graphs $X_i,X_j$ are isomorphic, and is not the case when these graphs have different numbers of closed walks of some length.
\end{enumerate}
\end{theorem}

\begin{proof}
By Theorem \ref{t34}, the quantum subgroup from Theorem \ref{t23} is $G^+(\widehat{\Gamma})$ itself, and this gives (1). As for (2), this follows from Proposition \ref{p24}, and from Proposition \ref{p22} (4).
\end{proof}

When the free factors are of the same type, or can be distinguished, the magic matrix $q$ is block diagonal, and we obtain the following result, which is our second main result, and which implies Theorem B:

\begin{theorem}\label{t36}
Let $\Gamma=\Gamma_1*\ldots*\Gamma_n$ be as above, with the graphs $X_i$ having no cut vertices.
\begin{enumerate}
\item If $\Gamma_1=\ldots=\Gamma_n=\Lambda$, with the same generating set, then $G^+(\widehat{\Gamma})=G^+(\widehat{\Lambda})\wr_*S_n^+$.

\item If $\Gamma=\Lambda_1^{*n_1}*\ldots*\Lambda_k^{*n_k}$, with the duals of the groups $\Lambda_a$ being pairwise not quantum isomorphic, for instance because their Cayley graphs have different numbers of closed walks of some length, then $G^+(\widehat{\Gamma})$ is the dual free product of the quantum groups $G^+(\widehat{\Lambda}_a)\wr_*S_{n_a}^+$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) This follows from Theorem \ref{t34} and Theorem \ref{t25} (2).

(2) By Theorem \ref{t35} (2), the fundamental representation of $G^+(\widehat{\Gamma})$ is block diagonal, with respect to the decomposition of $S$ coming from the groups $\Lambda_a^{*n_a}$. By applying Proposition \ref{p21} (2) several times, we conclude that $G^+(\widehat{\Gamma})$ is the dual free product of the quantum isometry groups of the duals of these groups, and the result follows from (1).
\end{proof}

Formulae of this type are known for the quantum automorphism groups of the finite graphs, in terms of their connected components, and of their blocks, the general framework being that of the free inhomogeneous wreath products from \cite{dfk}. Observe that the assumption on the cut vertices cannot be dropped, as shown by the free groups, with their standard generators, see section 2. In general, when the Cayley graphs $X_i$ have cut vertices, the groups $\Gamma_i$ can be further decomposed, either as free products, or by using nonstandard generators. As an example, consider the group $\mathbb Z_2*\mathbb Z=<c>*<t>$, with the generating set $\{t^{\pm1},(ct)^{\pm1}\}$. The elements $1,t,c,ct$ form a square, the Cayley graph is a tree of squares, with $2$ squares at each vertex, and so coincides with the Cayley graph of $\mathbb Z_4*\mathbb Z_4$, with its standard generators. Thus, by Proposition \ref{p12} (2), the corresponding quantum isometry group has the same tensor category as $H_2^+\wr_*S_2^+$.

Regarding the assumption in (2), this is satisfied for instance when the sets $S_a$ have different sizes, the number of closed walks of length $2$ being the number of generators. When this assumption is not satisfied, the free factors of different types are mixed. As a basic example, consider the group $\mathbb Z_4*(\mathbb Z_2\times\mathbb Z_2)$, with its standard generators. The Cayley graphs of the 2 free factors are squares, so by Theorem \ref{t35} (2) we have $q_{12}\neq0$. In fact, the duals of the 2 free factors are isomorphic, as explained after Proposition \ref{p14}, so the dual of our group is isomorphic to the dual of the free product of 2 copies of the Klein group, and by (1) the quantum isometry group is $H_2^+\wr_*S_2^+$, which is bigger than the dual free product of 2 copies of $H_2^+$, where $q_{12}=0$. In general, when the duals of 2 free factors are quantum isomorphic, without being isomorphic, there is no such formula. For the finite graphs, this is the situation where the free inhomogeneous wreath products cannot be used, the answer depending on the quantum isomorphism algebras, see \cite{dfk}.

\section{Plain groups and Kesten measures}

We recall that a plain group is a free product of finitely many finite groups, and of a free group of finite rank, see \cite{epi,has}. These groups are of interest in connection with the word problem, and with the geodetic graphs, which are the graphs having a unique geodesic between any $2$ vertices. Indeed, the plain groups have geodetic Cayley graphs, with respect to the generating set formed by the free generators and by all the nontrivial elements of the finite free factors, and a well-known question of Shapiro asks whether any group having a geodetic Cayley graph is plain, see \cite{aep,egp}. By putting together our results, we obtain:

\begin{theorem}\label{t41}
Let $A_1,\ldots,A_k$ be finite groups of order $\geq3$, with generating sets whose Cayley graphs have different numbers of closed walks of some length, and
$$\Gamma=F_n*\mathbb Z_2^{*m}*A_1^{*n_1}*\ldots*A_k^{*n_k}$$
with generating set formed by the standard generators of $F_n*\mathbb Z_2^{*m}$, and by the generators of the copies of the groups $A_a$. Then $G^+(\widehat{\Gamma})$ is the dual free product of the quantum group $H_{nm}^+$, and of the free wreath products $G^+(\widehat{A}_a)\wr_*S_{n_a}^+$, with $a=1,\ldots,k$.
\end{theorem}

\begin{proof}
A finite connected graph has a vertex which is not a cut vertex, for instance a leaf of a spanning tree. Thus a finite Cayley graph has no cut vertices, by transitivity, and if it has at least $3$ vertices, it has no bridges either, because an endpoint of a bridge is a cut vertex, unless it has valence $1$. We conclude that the bridges of the Cayley graph of $\Gamma$ are the edges coming from the generators of $F_n*\mathbb Z_2^{*m}$, the other edges belonging to cycles, and the result follows from Theorem \ref{t32} and Theorem \ref{t36} (2).
\end{proof}

Let us work out now the main particular cases. For the cyclic groups, with their standard generators, the result is as follows:

\begin{theorem}\label{t42}
Let $\Gamma=\mathbb Z_{s_1}*\ldots*\mathbb Z_{s_r}$ with $s_i\in\{2,3,\ldots,\infty\}$, with its standard generators, and let $n,m,n_c$ be the numbers of free factors of order $\infty,2,c$.
\begin{enumerate}
\item $G^+(\widehat{\Gamma})$ is the dual free product of the quantum group $H_{nm}^+$, and of the free wreath products $G^+(\widehat{\mathbb Z}_c)\wr_*S_{n_c}^+$, with $c$ ranging over the finite orders $c\geq3$ of the generators.

\item At $c\neq4$ these free wreath products are $(\mathbb Z_c\rtimes\mathbb Z_2)\wr_*S_{n_c}^+$, and are quantum subgroups of $O_2\wr_*S_{n_c}^+\subset H_{n_c0}^+$, having normal partial isometries as coordinates, and at $c=4$ the free wreath product is a copy of $H_2^+\wr_*S_{n_4}^+$.

\item The tensor category of $G^+(\widehat{\Gamma})$ depends only on the numbers $2n+m$ and $n_c$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) This follows from Theorem \ref{t41}, the Cayley graph of $\mathbb Z_c$ being the cycle with $c$ vertices, and the cycles of different lengths $c<c'$ having different numbers of closed walks of length $c$.

(2) This follows from Proposition \ref{p14}, the inclusion $\mathbb Z_c\rtimes\mathbb Z_2\subset O_2$ being compatible with the fundamental representations, and from Theorem \ref{t27}. The free wreath product formula at $c=4$ is due to Mandal \cite{ma2}.

(3) This follows from Proposition \ref{p12} (2), the Cayley graph being the tree of polygons having at each vertex $n_c$ polygons with $c$ sides, and $2n+m$ bridges.
\end{proof}

This result unifies the computations for the free powers of cyclic groups in \cite{bs1,bs2}, the dual free product results from \cite{gma}, and the free wreath product results from \cite{ma2}. As an example, for the modular group $PSL_2(\mathbb Z)=\mathbb Z_2*\mathbb Z_3$ we obtain the quantum group $\mathbb Z_2\,\widehat{*}\,S_3$, with $S_3=\mathbb Z_3\rtimes\mathbb Z_2$, the corresponding algebra being $C^*(\mathbb Z_2)*C(S_3)$, and for the Hecke groups we obtain $G^+(\widehat{\mathbb Z_2*\mathbb Z_c})=\mathbb Z_2\,\widehat{*}\,(\mathbb Z_c\rtimes\mathbb Z_2)$, at $c\neq4$. Also, for the group $\mathbb Z*\mathbb Z_2*\mathbb Z_3$ we obtain the quantum group $H_{11}^+\,\widehat{*}\,S_3$, with $H_{11}^+\subset U_3^+$ being monoidally equivalent to $H_3^+$, and having $O_2\times\mathbb Z_2$ as classical version.

Regarding (2), this explains the phenomenon from \cite{bs2} mentioned after Theorem \ref{t27}: when $c\to\infty$ the dihedral groups $\mathbb Z_c\rtimes\mathbb Z_2$ fill the group $O_2$, so the corresponding free wreath products fill $K_n=O_2\wr_*S_n^+$, and not the bigger quantum group $H_{n0}^+=G^+(\widehat{F}_n)$. In other words, the free wreath product operation is continuous with respect to $c\to\infty$, and the quantum isometry group is not, the polygons becoming bridges in the limit. As for the case $c=4$, here the quantum group $H_2^+\wr_*S_n^+$, with the fundamental representation coming from that of $G^+(\widehat{\mathbb Z}_4)$, is no longer a quantum subgroup of $H_{n0}^+$, its coordinates being not partial isometries.

In the cyclic case, the fact that the generators of different orders are not mixed can be seen as well directly, by counting walks. If $p$ is the smallest finite order $\geq3$ of the generators, then $N_{p-1}(x)=M+\delta_{ord(x),p}$, with $M$ being the number of walks of length $p-1$ on the regular tree with valence $|S|$, between $2$ neighbors, because the only word of length $p-1$ representing $x$ which does not reduce to it via the relations of type $s\bar{s}=1$ is $\bar{x}^{p-1}$. The program walks.py checks this formula, and the program planar.py checks that the projection onto the space $W$ from Theorem \ref{t34} belongs to the algebra generated by the operators $E_{abcd}$ from section 1, for the free powers of the finite cyclic groups, and that this is not the case for the free groups, for the small values of $a,b,c,d$ which are tested, in agreement with Theorem \ref{t27}.

Let us discuss now the complete generating sets, formed by all the nontrivial elements of the finite free factors. These are the generating sets appearing in connection with the geodetic graphs, mentioned at the beginning of this section, and for a free product of finite groups, the corresponding word length is the block length. Here the blocks of the Cayley graph are complete graphs, and the components of the quantum isometry group are as follows:

\begin{proposition}\label{p43}
Let $A$ be a finite group, with generating set $S=A-\{1\}$. Then $G^+(\widehat{A})$ is the quantum automorphism group $S_{\widehat{A}}^+$ of the algebra $C^*(A)$, with its canonical trace, in the sense of Wang \cite{wa2}, with fundamental representation obtained from the usual one by removing the trivial representation. When $A$ is abelian we obtain in this way the quantum permutation group $S_{|A|}^+$, acting on the dual of $A$.
\end{proposition}

\begin{proof}
By Proposition \ref{p13}, $G^+(\widehat{A})$ is the universal compact quantum group acting on $C^*(A)$ by preserving the trace, and the linear span of $S$. But this span is the orthogonal complement of the unit, with respect to the scalar product given by the trace, so the second condition follows from the first one. Thus we obtain the quantum automorphism group from \cite{wa2}, and the last assertion is clear, $C^*(A)$ being the algebra of functions on the dual of $A$, and the trace corresponding to the counting measure.
\end{proof}

In relation with the cyclic groups from Proposition \ref{p14}, at order 2 and 3 the 2 generating sets coincide, and we obtain the groups $S_2=\mathbb Z_2$ and $S_3=\mathbb Z_3\rtimes\mathbb Z_2$. At order 4 we obtain the quantum permutation group $S_4^+$, for the cyclic group $\mathbb Z_4$, and for the Klein group as well, which is bigger than the quantum group $H_2^+$ obtained with the standard generators, the inclusion $H_2^+\subset S_4^+$ being the one coming from the fact that the square has 4 vertices. For the plain groups, the result is as follows:

\begin{theorem}\label{t44}
Let $A_1,\ldots,A_k$ be finite groups, having pairwise distinct orders $\geq3$, and
$$\Gamma=F_n*\mathbb Z_2^{*m}*A_1^{*n_1}*\ldots*A_k^{*n_k}$$
with generating set formed by the standard generators of $F_n*\mathbb Z_2^{*m}$, and by the nontrivial elements of the copies of the groups $A_a$. Then $G^+(\widehat{\Gamma})$ is the dual free product of the quantum group $H_{nm}^+$, and of the free wreath products $S_{\widehat{A}_a}^+\wr_*S_{n_a}^+$, with $a=1,\ldots,k$.
\end{theorem}

\begin{proof}
This follows from Theorem \ref{t41} and Proposition \ref{p43}, the Cayley graphs of the groups $A_a$ being complete graphs, which have different numbers of closed walks of length $2$.
\end{proof}

Summarizing, Theorem \ref{t42} and Theorem \ref{t44} are the 2 extreme cases of Theorem \ref{t41}, with the blocks of the Cayley graph being polygons, and complete graphs. Observe that the complete graphs, and the polygons with an odd number of sides, are geodetic, and that the polygons with an even number of sides are not. It is conjectured that there are no other finite geodetic Cayley graphs, see \cite{aep}. In this picture, the bridges are the complete graphs with 2 vertices, and the special behavior of $H_{nm}^+$ comes from the fact that these blocks can appear either from a copy of $\mathbb Z_2$, or from a copy of $\mathbb Z$, with the stabilizer of the block being then trivial.

Here is a table containing the main examples that we have so far:
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{|l|l|}
\hline
Group, with its generating set&Quantum isometry group\\
\hline
$F_n*\mathbb Z_2^{*m}$, standard&$H_{nm}^+$\\
\hline
$\mathbb Z_2^{*m}$, standard&$H_m^+=\mathbb Z_2\wr_*S_m^+$\\
\hline
$\mathbb Z_2*\mathbb Z_3$, standard&$\mathbb Z_2\,\widehat{*}\,S_3$\\
\hline
$\mathbb Z_c^{*n}$ with $3\leq c<\infty$, $c\neq4$, standard&$(\mathbb Z_c\rtimes\mathbb Z_2)\wr_*S_n^+$\\
\hline
$\mathbb Z_4^{*n}$, standard&$H_2^+\wr_*S_n^+$\\
\hline
$A^{*n}$ with $A$ finite, complete&$S_{\widehat{A}}^+\wr_*S_n^+$\\
\hline
$\mathbb Z_4*(\mathbb Z_2\times\mathbb Z_2)$, standard&$H_2^+\wr_*S_2^+$\\
\hline
\end{tabular}
\end{center}

Let us discuss now the main characters. We recall that the compound free Poisson law associated to a positive measure $\rho$ on $\mathbb R$, having finite mass $t$, is given by
$$\pi_\rho=\lim_{k\to\infty}\left(\left(1-\frac{t}{k}\right)\delta_0+\frac{1}{k}\rho\right)^{\boxplus k}$$
with $\boxplus$ being the free convolution operation, and that the free cumulants of $\pi_\rho$ are the moments of $\rho$, so that $\pi_\rho\boxplus\pi_\nu=\pi_{\rho+\nu}$. See \cite{nsp}. Consider the following measures, which are the laws of the elements $g+g^{-1}$ in the group algebras of $\mathbb Z_c$ with $3\leq c\leq\infty$, and the law of the generator $g$ of $\mathbb Z_2$, with respect to the canonical trace:
$$\mu_c=\frac{1}{c}\sum_{k=1}^c\delta_{2\cos(2k\pi/c)}\quad,\quad\mu_\infty=\frac{dx}{\pi\sqrt{4-x^2}}\quad,\quad\mu_2=\frac{\delta_{-1}+\delta_1}{2}$$

Here $\mu_\infty$ is the arcsine law, supported on $[-2,2]$. The result regarding the main character $\chi=\sum_su_{ss}$, which is Theorem C, is as follows:

\begin{theorem}\label{t45}
For $\Gamma=\mathbb Z_{s_1}*\ldots*\mathbb Z_{s_r}$, with the above notations:
\begin{enumerate}
\item We have $\chi=\chi_0+\sum_c\chi_c$, with the characters of the blocks being free.

\item We have $law(\chi_0)=\pi_{\mu_2}$ when $2n+m\geq4$.

\item At $c\neq4$ we have $law(\chi_c)=(\delta_0+\mu_c)/2$ at $n_c=1$, and $law(\chi_c)=\pi_{\mu_c/2}$ at $n_c\geq4$.

\item At $c=4$ we have $law(\chi_c)=(\delta_0+\mu_\infty)/2$ at $n_c=1$, and $law(\chi_c)=\pi_{\mu_\infty/2}$ at $n_c\geq4$.

\item The image of $\chi$ in the group algebra of $\Gamma$ follows the law $\mu_\infty^{\boxplus n}\boxplus\mu_2^{\boxplus m}\boxplus_c\mu_c^{\boxplus n_c}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) This follows from Theorem \ref{t42}, the Haar state of a dual free product being the free product of the Haar states, by \cite{wan}.

(2) By Theorem \ref{t26} (2), the moments of $\chi_0$, which are the dimensions of the spaces $Fix(u^{\otimes k})$, are those of the main character of $H_N^+$, with $N=2n+m$. At $N\geq4$ these moments are the numbers of noncrossing partitions with blocks of even size, see \cite{int}, so the free cumulants are $0,1,0,1,\ldots$, which are the moments of $\mu_2$.

(3) On the dihedral group, in its representation on the span of $g,g^{-1}$, the main character takes the values $2\cos(2k\pi/c)$ on the rotations, and $0$ on the reflections, and this gives the first assertion. As for the second assertion, this follows from Theorem \ref{t42} and from the general results of Lemeux and Tarrago in \cite{lta}, which state that the main character of a free wreath product $G\wr_*S_n^+$ with $n\geq4$ follows the compound free Poisson law associated to the law of the main character of $G$. Observe that the Dirac mass at $0$ does not contribute to the free cumulants.

(4) As explained after Proposition \ref{p14}, the quantum group $G^+(\widehat{\mathbb Z}_4)$ is monoidally equivalent to $O_2$, with the fundamental representations corresponding to each other. Thus its main character has the same moments as the main character of $O_2$, whose law is $(\delta_0+\mu_\infty)/2$, by the same computation as in (3). The second assertion follows from \cite{lta}, as before.

(5) The image of $\chi$ is the sum of the elements of $S$, and the elements $g_i+g_i^{-1}$ with $s_i\geq3$, and $g_i$ with $s_i=2$, are free with respect to the trace, with laws $\mu_{s_i}$.
\end{proof}

The law in (5) is the spectral measure of the adjacency operator of the Cayley graph, which is, up to a rescaling by $|S|$, the Kesten measure of the random walk on $\Gamma$, in the sense of \cite{kes}. Thus, at the level of the main characters, the passage from $\Gamma$ to its quantum isometry group replaces the free convolution powers $\mu_c^{\boxplus n_c}$ by the compound free Poisson laws $\pi_{\mu_c/2}$, and the free convolution $\mu_\infty^{\boxplus n}\boxplus\mu_2^{\boxplus m}$ by the compound free Poisson law $\pi_{\mu_2}$, which is a free Bessel law. As an example, for the modular group, where $\chi_0$ is the generator of $\mathbb Z_2$, we obtain the law $\mu_2\boxplus(\delta_0+\mu_3)/2$, instead of the Kesten measure $\mu_2\boxplus\mu_3$.

At $c\neq4$ the formula $law(\chi_c)=\pi_{\mu_c/2}$ was obtained in \cite{bs2}, by using a direct computation, under the weaker assumption $n_c\geq2$. As for the law at $c=4$, which follows from the computation of Mandal in \cite{ma2} and from \cite{lta}, this is the same as the law of the main character of the quantum group $K_n=O_2\wr_*S_n^+$ from Theorem \ref{t27}, computed in \cite{bs2}. In other words, from the point of view of the main character, the square behaves like the circle, and not like the other polygons. Finally, in the context of Theorem \ref{t44}, the same methods apply. For a finite group $A$ with $|A|\geq4$, the main character of $S_{\widehat{A}}^+$, in the representation from Proposition \ref{p43}, follows the law of $\gamma-1$, with $\gamma$ being a free Poisson variable of parameter 1, and for the free powers $A^{*n}$ with $n\geq4$ we obtain the compound free Poisson law associated to this law.

Summarizing, we have a complete picture for the plain groups, with respect to the generating sets coming from the free factors, in the case where the finite free factors can be distinguished by counting closed walks, with the general case being covered by Theorem \ref{t35}. At the level of the main characters, the conclusion is that the passage from $\Gamma$ to its quantum isometry group replaces the Kesten measure, which is a free convolution of free convolution powers, by a free convolution of compound free Poisson laws.

\section{Infinite graphs and partial symmetries}

We discuss now the quantum automorphism groups of the infinite graphs, constructed by Rollier and Vaes in \cite{rva}. These are the objects behind the quantum isometry groups from sections 1-4, via the Cayley graphs. Let $X$ be a graph, with countable vertex set $I$, and with adjacency matrix $d\in M_I(0,1)$, which is symmetric, with zeroes on the diagonal. We say that $X$ is locally finite when each vertex has finitely many neighbors. When $X$ is connected and locally finite, its automorphism group $G(X)$ is, with the topology of pointwise convergence, a locally compact totally disconnected group, whose vertex stabilizers are compact open subgroups. A matrix of projections $u=(u_{ij})_{i,j\in I}$ is called magic when the projections in each row and in each column are pairwise orthogonal, and sum up to 1, in the strict, or strong, sense.

\begin{theorem}\label{t51}
Let $X$ be a connected locally finite graph. The universal $*$-algebra $\mathcal O(G^+(X))$ generated by the entries of a magic matrix $u$ commuting with the adjacency matrix, $du=ud$, is a multiplier Hopf $*$-algebra, with comultiplication given by $\Delta(u_{ij})=\sum_ku_{ik}\otimes u_{kj}$, with strict convergence, and it has positive faithful left and right invariant functionals. Thus $\mathcal O(G^+(X))$ is an algebraic quantum group in the sense of Van Daele, and its completion is a locally compact quantum group $G^+(X)$.
\end{theorem}

\begin{proof}
This is the main result of \cite{rva}. The multiplier Hopf $*$-algebra part is elementary, the sums being finite when applied to the elements of $\mathcal O(G^+(X))$, by local finiteness and connectedness, and the difficulty is the existence of the Haar functionals, in the sense of \cite{vda}. This comes from a unitary 2-category $\mathcal C^+(X)$, whose morphisms are spanned by the matrices $T^K$ counting the homomorphisms $K\to X$, with $K$ ranging over the planar bi-labeled graphs, as in \cite{mro}, the planar ones being those generated by the edge, the multiplication and the unit. The 0-cells are the quantum orbits, and the Haar functional comes from the dimension theory of this 2-category.
\end{proof}

We denote by $\mathcal C(X)$ the similar 2-category, with $K$ ranging over all bi-labeled graphs. When $X$ is finite, $G^+(X)$ is the usual quantum automorphism group, from \cite{ban}, see also \cite{int,bi2}, and in general, $G^+(X)$ contains $G(X)$, as classical version. Here are some explicit formulae, from \cite{rva}, involving the quantum orbits, given by $i\approx j$ when $u_{ij}\neq0$:

\begin{proposition}\label{p52}
For a connected locally finite graph $X$, there is a function $\mu:I\to(0,\infty)$, unique up to a scalar, such that, with $e\in I$ being a base vertex:
\begin{enumerate}
\item The left Haar functional is given by $h_e(u_{ij})=\mu_j/\mu_e$ for $i\approx j$.

\item The modular element $\delta$ is central, and given by $\delta u_{ij}=(\mu_i/\mu_j)u_{ij}$.

\item $G^+(X)$ is compact iff some quantum orbit is finite, iff $\mathcal O(G^+(X))$ is unital.

\item If $G(X)$ is unimodular and transitive, then $G^+(X)$ is unimodular.
\end{enumerate}
\end{proposition}

\begin{proof}
This is from \cite{rva}, where the function $\mu$ appears as the ratio of the left and right dimensions in the 2-category $\mathcal C^+(X)$. In the classical case, $\mu_j$ is the Haar measure of the stabilizer of $j$.
\end{proof}

The examples in \cite{rva} show that the quantum and classical pictures can be quite different. There are connected locally finite graphs with $G(X)$ compact and $G^+(X)$ noncompact, or nonunimodular, and graphs with $G(X)$ nonunimodular and $G^+(X)$ unimodular, the constructions there using the quantum isomorphic but nonisomorphic finite graphs. Also, for the $n$-regular tree with $n\geq3$, the quantum group $G^+(X)$ is not coamenable. On the other hand, there are some limitations of the construction, which will be important for us:

\medskip

(1) For the disconnected graphs, $G^+(X)$ cannot be defined in general as a locally compact quantum group, because it would have to contain the dual free product of the quantum automorphism groups of the components, which is not locally compact when one of these quantum groups is noncompact, and another one is nontrivial.

\medskip

(2) The generator $u_{ee}$ is group-like, but in general not central, so the vertex stabilizer is in general not a compact open quantum subgroup in the sense of Kalantar, Kasprzak and Skalski \cite{kks}, and the quantum homogeneous space must be described by a coideal.

\medskip

(3) The algebra $\mathcal O(G^+(X))$ might have few finite dimensional representations, which are all that is seen by the discrete quantum automorphism group mentioned below. In fact, by \cite{dsl}, there are finite graphs whose quantum automorphism group is infinite, with the corresponding discrete quantum group being trivial.

\medskip

There is as well a discrete version of the theory, due to Voigt \cite{voi}, with a discrete quantum automorphism group defined for any graph, which is the discretization of $G^+(X)$, when $X$ is connected and locally finite, its dual being the Bohr compactification of the dual of $G^+(X)$, see also \cite{gsk} for the infinite quantum permutations, and \cite{rol} for an equivariant Tannaka-Krein theorem, covering the colored, weighted and directed graphs, the simplicial complexes, and the connected locally finite quantum graphs, with the quantum Cayley graphs from \cite{bgm} as examples. Finally, we have the following result, also from \cite{rva}, which is of categorical nature:

\begin{theorem}\label{t53}
For connected locally finite graphs $X,Y$, the following hold:
\begin{enumerate}
\item The following are equivalent: $X,Y$ are quantum isomorphic, there is a magic matrix over a nonzero $*$-algebra intertwining their adjacency matrices, and $X,Y$ have the same pointed homomorphism counts from the finite planar graphs. Moreover, in this case $G^+(X)$ and $G^+(Y)$ are monoidally equivalent.

\item $X$ has no quantum symmetry, $G^+(X)=G(X)$, precisely when the natural functor $\mathcal C^+(X)\to\mathcal C(X)$ is an equivalence.
\end{enumerate}
\end{theorem}

\begin{proof}
This is from \cite{rva}, the first assertion extending the results of Man\v{c}inska and Roberson \cite{mro} for the finite graphs, with the monoidal equivalence coming from a bi-Galois object. As for the second assertion, this comes from the fact that, with all bi-labeled graphs instead of the planar ones, one obtains the algebra of locally constant functions on $G(X)$.
\end{proof}

Let us discuss now the partial symmetries of the graphs, and their relation with the above quantum groups. A matrix of projections is called submagic when the projections in each row and in each column are pairwise orthogonal, with no condition on their sums. In the classical case, the submagic matrices with entries in $\{0,1\}$ are the partial permutations, that is, the bijections between subsets of $I$. The quantum partial permutations, and the quantum partial automorphisms $\widetilde{G}^+(X)$ of the graphs, were studied in \cite{qpp}, by using a compressed version of the relation $du=ud$, and we will come back to them in section 6. Here we use the relation $du=ud$ itself:

\begin{definition}\label{d54}
Given a countable locally finite graph $X$, with adjacency matrix $d$, we let $C(\dot{G}^+(X))$ be the universal unital $C^*$-algebra generated by the entries of a submagic matrix $u=(u_{ij})_{i,j\in I}$, with $du=ud$. We denote by $\varepsilon_0:C(\dot{G}^+(X))\to\mathbb C$ the character given by $u\to0$.
\end{definition}

Here the sums in $du=ud$ are finite, by local finiteness, and the universal algebra exists, because its generators are projections, and so have norm $\leq1$. The zero matrix satisfies the relations, so $\varepsilon_0$, which corresponds to the empty map, is indeed a character. For the empty graph on $N$ vertices we obtain the quantum partial permutations, $\dot{G}^+(X)=\widetilde{S}_N^+$, and for the complete graph on $N$ vertices we obtain $C(\dot{G}^+(X))=\mathbb C\oplus C(S_N^+)$, see \cite{qpp}. We denote by $\dot{G}(X)$ the classical version of $\dot{G}^+(X)$, that is, the character space of $C(\dot{G}^+(X))$, and we have:

\begin{proposition}\label{p55}
Let $X$ be a connected locally finite graph. The elements of $\dot{G}(X)$ are the automorphisms of $X$, and the empty map. When $G(X)$ is noncompact, $\dot{G}(X)$ is the one-point compactification of $G(X)$, with the empty map as point at infinity, and when $G(X)$ is compact, the empty map is an isolated point.
\end{proposition}

\begin{proof}
A character corresponds to a submagic matrix $f$ with entries in $\{0,1\}$, that is, to a partial bijection, with $df=fd$. Since $d$ is symmetric we have $df^t=f^td$ too, so $d$ commutes with $f^tf$ and $ff^t$, which are the indicator functions of the domain and of the image. Thus there is no edge between the domain and its complement, and by connectedness, the domain is $\emptyset$ or $I$, and the same for the image. In the first case $f$ is the empty map, and in the second case $f$ is a bijection preserving the edges, that is, an automorphism. Conversely, the automorphisms and the empty map give characters.

The character space has the topology of the coordinatewise convergence, which on $G(X)$ is the pointwise convergence topology. The sets $C_{ia}=\{f\in G(X)\,|\,f(a)=i\}$ are empty or cosets of the vertex stabilizers, so they are compact open. Thus a subset $K\subset G(X)$ is relatively compact iff the set $K(a)$ is finite, for one, or equivalently all vertices $a$. Now the basic neighborhoods of the empty map are the sets of characters vanishing on finitely many generators $u_{i_ra_r}$, whose intersections with $G(X)$ are the complements of the compact sets $C_{i_1a_1}\cup\ldots\cup C_{i_ka_k}$. Since any compact set is contained in a finite union of such sets $C_{ia}$, with $a$ fixed, we conclude that the neighborhoods of the empty map are the complements of the compact subsets of $G(X)$, as claimed.
\end{proof}

In the quantum case, the representations of $C(\dot{G}^+(X))$ can be described as follows, the result being from \cite{qpp}:

\begin{proposition}\label{p56}
Let $u$ be a submagic matrix of projections on a Hilbert space $H$, indexed by the vertices of a locally finite graph $X$, with $du=ud$.
\begin{enumerate}
\item If $X$ is connected, there is a projection $e$ such that $\sum_au_{ia}=e=\sum_ju_{jb}$ strongly, for any $i,b$, and $u$ is a magic matrix on $eH$, and is zero on $(1-e)H$.

\item In general, with $X_r$ being the connected components, $u$ comes from a submagic matrix $(e_{rs})$ of projections on $H$, and from quantum isomorphisms $X_s\to X_r$ on the spaces $e_{rs}H$.
\end{enumerate}
\end{proposition}

\begin{proof}
For (1), let $R_i$ be the strong sum of the row $i$. If $j$ is a neighbor of $i$, then for any $b$ we have $u_{jb}\leq\sum_{k\sim i}u_{kb}=\sum_{a\sim b}u_{ia}\leq R_i$, so $R_j\leq R_i$, and by symmetry and connectedness all the row supports coincide, and the same holds for the columns. Both are the projection onto the closed span of the ranges of the entries, and this gives the result. As for (2), this follows by applying the same argument to the blocks of $u$ indexed by pairs of components. See \cite{qpp}.
\end{proof}

We can now state and prove our main result regarding the partial symmetries, which is Theorem D:

\begin{theorem}\label{t57}
Let $X$ be a connected locally finite graph, and let $C_0(G^+(X))$ be the universal $C^*$-algebra of the locally compact quantum group $G^+(X)$.
\begin{enumerate}
\item We have an isomorphism $\ker\varepsilon_0\simeq C_0(G^+(X))$, mapping coordinates to coordinates.

\item Thus $C(\dot{G}^+(X))=\mathbb C\oplus C(G^+(X))$ when $G^+(X)$ is compact, and $C(\dot{G}^+(X))$ is the unitization of $C_0(G^+(X))$ otherwise, so that $\dot{G}^+(X)$ is the one-point compactification of $G^+(X)$.

\item The formula $\Delta(u_{ij})=\sum_ku_{ik}\otimes u_{kj}$ defines a coproduct on $C(\dot{G}^+(X))$, with values in $C(\dot{G}^+(X))\otimes C(\dot{G}^+(X))$, precisely when $G^+(X)$ is compact.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) This is from \cite{qpp}, the idea being as follows. The kernel of $\varepsilon_0$ is the closure of the algebra spanned by the nonempty words in the generators $u_{ij}$. By Proposition \ref{p56} (1), in any representation of $\ker\varepsilon_0$ the strict row and column sums of $u$ are the identity, on the nondegenerate part, and one can check, by using paths in $X$, that these sums converge strictly on the algebra of words. Thus we obtain a morphism $C_0(G^+(X))\to\ker\varepsilon_0$, and the universal property of $C(\dot{G}^+(X))$ gives the inverse morphism.

(2) The ideal $\ker\varepsilon_0$ has codimension 1, so $C(\dot{G}^+(X))=\ker\varepsilon_0+\mathbb C1$. By Proposition \ref{p52} (3), $C_0(G^+(X))$ is unital precisely when $G^+(X)$ is compact, and this gives the result.

(3) When $G^+(X)$ is compact, all the quantum orbits are finite, by Proposition \ref{p52} (3), and since $u_{ik}=0$ unless $i\approx k$, the sums are finite. The matrix $\Delta(u)$ is then submagic, the summands in each entry being orthogonal, and we have $d\Delta(u)=\Delta(u)d$, by using $du=ud$ once in each leg:
$$\sum_ld_{il}\sum_ku_{lk}\otimes u_{kj}=\sum_k(ud)_{ik}\otimes u_{kj}=\sum_mu_{im}\otimes(du)_{mj}=\sum_mu_{im}\otimes(ud)_{mj}$$
Thus we obtain a coproduct, by universality. Conversely, when $G^+(X)$ is noncompact, pick a vertex $i$, whose quantum orbit is infinite. The elements $u_{ik}\otimes u_{ki}$ with $k\approx i$ are nonzero, mutually orthogonal projections, so the series $\sum_ku_{ik}\otimes u_{ki}$ does not converge in norm. The same happens when this series is interpreted in the strict sense. Indeed, its sum $P$ is then a projection in the multiplier algebra of $I\otimes I$, with $I=\ker\varepsilon_0$, and if this projection belonged to the tensor square of $C(\dot{G}^+(X))$, it would belong to $I\otimes I$, its slices by $\varepsilon_0$ being zero. But then the partial sums, which are their own products by $P$, would converge to $P$ in norm.
\end{proof}

Observe the analogy with the classical case, where by Proposition \ref{p55} the composition of partial maps is discontinuous at the pair formed by 2 copies of the empty map, when $G(X)$ is noncompact, because if $f_n\to\emptyset$ then $f_n^{-1}\to\emptyset$ too, and $f_n^{-1}f_n=1$. Thus, $\dot{G}^+(X)$ is a compact quantum semigroup only in a weak sense, with the coproduct being defined at the von Neumann algebra level \cite{qpp}, and the locally compact quantum group lives on the ideal $\ker\varepsilon_0$. In addition, Proposition \ref{p56} (1) shows that the finite dimensional representations of $C(\dot{G}^+(X))$ are the direct sums of nondegenerate representations of $C_0(G^+(X))$ and of zero blocks, with the zero blocks corresponding to the point at infinity. As for the disconnected graphs, here $C(\dot{G}^+(X))$ still exists, with its representations being described by Proposition \ref{p56} (2), and this is a replacement for $G^+(X)$, which in general does not exist as a locally compact quantum group, as explained above. We will compute this algebra in section 6, for the finite graphs.

\section{Trees and quantum partial permutations}

We discuss here the liberation problem for the totally disconnected groups. By a theorem of van Dantzig, any locally compact totally disconnected group $L$ has a compact open subgroup $K$, see \cite{hro}. When $L$ is compactly generated, we can construct a Cayley-Abels graph, as follows: we choose a compact open set $A=A^{-1}$ generating $L$, with $KAK=A$, and we let $X$ be the graph having as vertices the cosets $gK$, with $gK-gaK$ for $a\in A$. This graph is connected and locally finite, $L$ acts on it vertex-transitively, with the vertex stabilizers being the conjugates of $K$, and the kernel of the action is a compact normal subgroup contained in $K$. Also, any 2 Cayley-Abels graphs of $L$ are quasi-isometric. See Kr\"on and M\"oller \cite{kmo}.

\begin{definition}\label{d61}
Given a compactly generated totally disconnected group $L$, and a Cayley-Abels graph $X$ for it, we call free version of $L$, with respect to $X$, the locally compact quantum group $G^+(X)$ from \cite{rva}.
\end{definition}

For a finitely generated discrete group $\Gamma$, with $K=\{1\}$, the Cayley-Abels graphs are the Cayley graphs, and the free version is the quantum automorphism group of the Cayley graph, which contains $\Gamma$. By \cite{rva}, the category of the finite type $G^+(X)$-equivariant bimodules over $l^\infty(\Gamma)$ is then equivalent to the representation category of the quantum isometry group $G^+(\widehat{\Gamma})$, whose dual is called there the planar quantization of $\Gamma$, and the quotient map in Proposition \ref{p12} (1) is an isomorphism precisely when $G^+(X)=\Gamma$. Thus, the results in sections 1-4 compute the tensor categories associated to the free versions of the plain groups. We have:

\begin{proposition}\label{p62}
The free version $G^+(X)$ of a compactly generated totally disconnected group $L$, with respect to a Cayley-Abels graph $X$, has the following properties:
\begin{enumerate}
\item It contains $G(X)$, and so $L$ modulo a compact normal subgroup, as classical version.

\item It is noncompact precisely when $L$ is noncompact.

\item It is unimodular when $G(X)$ is unimodular.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The characters of $C_0(G^+(X))$ are the automorphisms of $X$, by Proposition \ref{p55} and Theorem \ref{t57}, and the image of $L$ in $G(X)$ is $L$ modulo a compact normal subgroup, by \cite{kmo}.

(2) If $L$ is noncompact then $L/K$ is infinite, because $K$ is compact open. Thus $X$ is infinite, and since $L$ acts transitively, there is only one quantum orbit, which is infinite, and so $G^+(X)$ is noncompact, by Proposition \ref{p52} (3). Conversely, if $L$ is compact then $X$ is finite, and so $G^+(X)$ is compact.

(3) This follows from Proposition \ref{p52} (4), $G(X)$ being transitive, because $L$ is.
\end{proof}

There are several issues with this definition. First, the classical version $G(X)$ is in general bigger than the image of $L$, as shown for instance by the free groups, where $G(X)$ is the automorphism group of the regular tree, which is not discrete. Second, the free version depends on the choice of $X$, and this even up to monoidal equivalence, and already for the finite groups:

\begin{proposition}\label{p63}
The Klein group $L=\mathbb Z_2\times\mathbb Z_2$, with $K=\{1\}$, has the square and the tetrahedron as Cayley-Abels graphs, coming from the generating sets $\{a,b\}$ and $\{a,b,ab\}$, and the corresponding free versions are $H_2^+$ and $S_4^+$. These $2$ quantum groups are not monoidally equivalent.
\end{proposition}

\begin{proof}
The quantum automorphism groups of the square and of the tetrahedron are well-known to be $H_2^+$ and $S_4^+$, and these are cocycle twists, $H_2^+=O_2^{-1}$ and $S_4^+=SO_3^{-1}$. Thus, their tensor categories are those of $O_2$ and $SO_3$. See \cite{int}. But these latter categories are not equivalent, because the group of the invertible objects is $\mathbb Z_2$ for $O_2$, coming from the determinant, and is trivial for $SO_3$.
\end{proof}

In fact, when $L$ is compact we can take $K=L$, and the corresponding Cayley-Abels graph is a point, whose quantum automorphism group is trivial. Also, already for the Cayley graphs, the quantum isometry groups from sections 1-4 depend on the generating set, the group $\mathbb Z$ being an exception, as shown by Mandal \cite{man}. Thus, the free version must be regarded as an invariant of the pair $(L,X)$, in the same way as, in the compact case, the liberation of a compact Lie group depends on its embedding into a unitary group.

A third issue is that the stabilizer of a vertex is in general not a compact open quantum subgroup, as explained in section 5, so a quantum version of the van Dantzig theorem cannot hold in a naive form. On the other hand, the quantum Hecke pairs and the quantum Schlichting completion of Skalski, Vergnioux and Voigt \cite{svv} produce locally compact quantum groups with compact open quantum subgroups, and the categories of the equivariant bimodules in \cite{rva} quantize the $C^*$-tensor categories associated by Arano and Vaes \cite{ava} to the pairs formed by a totally disconnected group, and a compact open subgroup. Finally, regarding the vertex stabilizers themselves, the quantum automorphism groups of the finite rooted trees are obtained from the trivial group by iterating the dual free products and the free wreath products by quantum permutation groups, by \cite{dkr}, and the quantum automorphism group of the infinite homogeneous rooted tree was constructed in \cite{bro}, in connection with the self-similar quantum groups. In the unrooted case, where the classical theory is that of the universal groups of Burger and Mozes \cite{bmo}, with a prescribed local action, nothing seems to be known.

Let us look now at examples. In view of the above, the basic examples are the discrete groups, with their Cayley graphs, and the compact groups, where everything is trivial, and so the interesting examples must be nondiscrete and noncompact. As a main example, consider the automorphism group $G(T_N)$ of the $N$-regular tree, which is compactly generated, totally disconnected, and acts transitively on $T_N$, with compact open stabilizers. Thus $T_N$ is a Cayley-Abels graph for $G(T_N)$, with the compact open subgroup $K$ being the stabilizer of a vertex, and we have the following result, which is a consequence of the work in \cite{rva}, and of Theorem \ref{t26}:

\begin{theorem}\label{t64}
The free version $G^+(T_N)$ of the automorphism group $G(T_N)$ of the $N$-regular tree, with $N\geq3$, has the following properties:
\begin{enumerate}
\item It is noncompact and unimodular, and it contains $G(T_N)$ as classical version.

\item Its category of finite type equivariant bimodules over the vertex algebra is given by the noncrossing partitions with blocks of even size.

\item This category has fiber functors producing the quantum groups $H_{nm}^+$ with $2n+m=N$, one for each of the groups $F_n*\mathbb Z_2^{*m}$, which act simply transitively on $T_N$.

\item It is not coamenable, and it is not classical.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The group $G(T_N)$ is transitive, and unimodular, because for any vertices $x,y$ the orbit of $y$ under the stabilizer of $x$ is the sphere around $x$ containing $y$, whose size only depends on the distance between $x$ and $y$. Thus Proposition \ref{p62} applies.

(2,3) These assertions come from the above equivalence of categories, and from Theorem \ref{t26}, applied to the groups $F_n*\mathbb Z_2^{*m}$ with $2n+m=N$, whose Cayley graphs are all equal to $T_N$.

(4) The noncoamenability is from \cite{rva}, and since the locally compact groups, viewed as locally compact quantum groups, are coamenable, this shows that $G^+(T_N)$ is not classical.
\end{proof}

Thus, in the totally disconnected setting, the analogue of the liberation $S_N\to S_N^+$ is the liberation $G(T_N)\to G^+(T_N)$, and the analogue of the passage from all partitions to the noncrossing ones is the passage from all graphs to the planar ones. By Theorem \ref{t42} we have a similar picture for the trees of polygons, with the categories being those of the dual free products there.

Let us go back now to the partial symmetries from section 5. The compactification $\dot{G}^+(X)$ constructed there is the smallest object of this type, and there is as well a biggest one, the quantum semigroup of all quantum partial automorphisms, from \cite{qpp}. Let us explain how the results in \cite{qpp} fit with the above, and compute $\dot{G}^+(X)$ for the finite graphs. We start with:

\begin{definition}\label{d65}
Given a countable graph $X$, with vertex set $I$ and adjacency matrix $d$, we let $C(\widetilde{G}^+(X))$ be the universal unital $C^*$-algebra generated by the entries of a submagic matrix $u=(u_{ia})_{i,a\in I}$, with the following relations:
$$u_{ia}u_{jb}=0\quad\mbox{when}\quad i\neq j,\ a\neq b,\ d_{ij}\neq d_{ab}$$
For the graph having no edges, we use the notation $\widetilde{S}_I^+$, or $\widetilde{S}_N^+$ when $|I|=N$.
\end{definition}

Here the relations say that the assignments $a\to i$ and $b\to j$ cannot both occur when the pairs $ij$ and $ab$ are not of the same type, edge or non-edge. For a finite graph, they are equivalent to the compressed commutation relation $R(du-ud)C=0$ used in \cite{qpp}, with $R,C$ being the diagonal matrices formed by the row and column sums of $u$. Indeed, the entries of the matrix $R(du-ud)C$ are the sums $\sum_{aj}(d_{ij}-d_{ab})u_{ia}u_{jb}$, and we can multiply by $u_{ia}$ at left, and by $u_{jb}$ at right. The characters of $C(\widetilde{G}^+(X))$ are the partial isomorphisms between the induced subgraphs of $X$. These form a compact space $\widetilde{G}(X)$, which is an inverse semigroup, containing $G(X)$, with the composition being discontinuous when $X$ is infinite. In the case of the graph having no edges, we obtain the space $\widetilde{S}_I$ of the partial permutations of $I$. We have:

\begin{proposition}\label{p66}
The partial symmetries are related as follows:
\begin{enumerate}
\item For a locally finite graph $X$ we have $\dot{G}^+(X)\subset\widetilde{G}^+(X)\subset\widetilde{S}_I^+$.

\item When $I$ is infinite, $S_I$ is dense in $\widetilde{S}_I$. Also, for the Rado graph, $G(X)$ is dense in $\widetilde{G}(X)$.

\item For a connected locally finite graph $X$, the closure of $G(X)$ in $\widetilde{G}(X)$ is contained in the space $\dot{G}(X)=G(X)\cup\{\emptyset\}$, with equality when $G(X)$ is noncompact.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The second inclusion is clear. Regarding the first one, assume that $u$ is submagic, with $du=ud$. By multiplying the formula $\sum_kd_{ik}u_{kb}=\sum_ku_{ik}d_{kb}$ by $u_{ia}$ at left, and by $u_{jb}$ at right, we obtain $d_{ij}u_{ia}u_{jb}=d_{ab}u_{ia}u_{jb}$, so the relations in Definition \ref{d65} hold.

(2) The basic neighborhoods of a partial permutation $f$ consist of the partial permutations $g$ having the same entries as $f$ on $F\times F$, with $F\subset I$ finite. Let $f_F$ be the restriction of $f$ to the set of the elements $a\in F$ with $f(a)\in F$. We can extend $f_F$ to a partial bijection defined on $F$, by sending the remaining elements of $F$ to distinct points outside $F$, then to a partial bijection whose image contains $F$ too, by choosing preimages outside $F$, and then to a permutation $g$ of $I$, which is in the neighborhood. For the Rado graph the argument is similar, by using the extension property of this graph, which shows that at each step the new points can be chosen outside any given finite set.

(3) The space $\dot{G}(X)$ is closed in $\widetilde{G}(X)$, by (1), and the result follows from Proposition \ref{p55}.
\end{proof}

Thus, the partial symmetries play different roles, depending on the graph. For the infinite sets, and for the homogeneous graphs like the Rado graph, the partial symmetries are limits of symmetries, and $\widetilde{G}(X)$ is a compactification of the Polish group $G(X)$. For the connected locally finite graphs the situation is rigid, the only new limit point being the empty map, as in Theorem D. In the quantum case, the main results in \cite{qpp} are as follows:

\begin{theorem}\label{t67}
The algebras $A=C(\widetilde{G}^+(X))$ have the following properties:
\begin{enumerate}
\item The unit and the words $u_{i_1a_1}\ldots u_{i_ka_k}$ such that any $2$ consecutive assignments are compatible, in the sense of Definition \ref{d65}, form a linear basis of the $*$-algebra generated by the coordinates.

\item Any polynomial in the coordinates attains its norm in a finite dimensional representation of $A$.

\item The fixed point projections $u_{ii}$ are free, in the sense that they generate a copy of the universal $C^*$-algebra generated by projections $p_i$ with $i\in I$, which is a retract of $A$.

\item When $X$ is finite, $\Delta(u_{ia})=\sum_ku_{ik}\otimes u_{ka}$ defines a coproduct on $A$, and the only state of $A$ which is left and right invariant is the evaluation at the empty map. When $X$ is infinite this series does not converge in norm, and defines a coproduct only at the level of the bidual of $A$.
\end{enumerate}
\end{theorem}

\begin{proof}
All this is from \cite{qpp}. Here 2 assignments $a\to i$ and $b\to j$ are called compatible when $i\neq j$, $a\neq b$ and $d_{ij}=d_{ab}$, and the assertions (1,2,3) are proved there for the finite graphs, the general case being obtained by taking inductive limits, the algebras of the finite induced subgraphs being retracts of $A$.
\end{proof}

In particular, by (4), the Haar integration is lost when passing to the partial symmetries, in agreement with the fact that a finite semigroup with a zero element has no invariant probability measure, apart from the Dirac mass at the zero element. As for (2), this shows that these algebras are residually finite dimensional. Regarding now the relation with the quantum permutations, we have the following result:

\begin{proposition}\label{p68}
Let $u$ be a submagic matrix of projections on a Hilbert space $H$, indexed by a countable set $I$, with strong row and column sums $R_i$ and $C_a$, and consider the following matrix, indexed by $I\sqcup I$:
$$w=\begin{pmatrix}u&diag(1-R_i)\\ diag(1-C_a)&u^t\end{pmatrix}$$
\begin{enumerate}
\item The matrix $w$ is magic.

\item Thus, for $|I|=N$ finite, $C(\widetilde{S}_N^+)$ is a retract of $C(S_{2N}^+)$.

\item When $I$ is infinite, any submagic matrix on $H$ indexed by a finite subset $F\subset I$ is the corner of a magic matrix on $H$, indexed by $I$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) This is from \cite{qpp}. The entries of the row of $w$ coming from $i$ in the first copy of $I$ are the projections $u_{ia}$ and $1-R_i$, which are pairwise orthogonal and sum up to $1$, and the same holds for the other rows, and for the columns.

(2) We have a morphism $C(S_{2N}^+)\to C(\widetilde{S}_N^+)$ given by the matrix $w$ associated to the universal submagic matrix, and a morphism in the other sense, given by the corner of the universal magic matrix, and their composition is the identity of $C(\widetilde{S}_N^+)$.

(3) We apply (1) to our submagic matrix, we identify $F\sqcup F$ with a subset of $I$ containing $F$, and we complete the magic matrix that we obtain with the identity.
\end{proof}

Here (3) is the quantum counterpart of the density of $S_I$ in $\widetilde{S}_I$, from Proposition \ref{p66}. In terms of the infinite quantum permutations from \cite{gsk,voi}, this shows that the finite corners of an infinite magic matrix satisfy no relations, apart from the submagic ones, and that the estimates for the polynomials in the finite corners are the same as those for the submagic matrices. As for the connected locally finite graphs, here the corners of the magic matrices commuting with $d$ satisfy many relations, the corresponding surjection $C(\widetilde{G}^+(X))\to C(\dot{G}^+(X))$ being far from injective, by Proposition \ref{p66} (3).

Regarding the Rado graph, where $G(X)$ is dense in $\widetilde{G}(X)$, one might expect a similar result to hold, with the Rado graph being homogeneous in the quantum sense. However, this is not the case. Indeed, it was shown by Voigt in \cite{voi}, in the finite dimensional case, and then by Ismaeel in \cite{ism}, in general, that the Rado graph has no quantum symmetry, in the sense that the entries of any magic matrix indexed by its vertices, and satisfying the relations in Definition \ref{d65}, commute. Thus, the entries of the corners of such matrices must commute too. Here is a concrete witness for this phenomenon, on 4 vertices, with an elementary proof:

\begin{proposition}\label{p69}
Let $X$ be the Rado graph. There is a magic matrix $u$ on $\mathbb C^2$, indexed by a set $F$ of $4$ vertices of $X$, and satisfying the relations in Definition \ref{d65}, which is not the corner of a magic matrix on $\mathbb C^2$ indexed by the vertices of $X$, satisfying the same relations.
\end{proposition}

\begin{proof}
Let $F=\{1,2,3,4\}$ be a set of 4 vertices of $X$, with no edges between them, and let $p,q$ be 2 projections of rank 1 on $\mathbb C^2$, with $q\neq p,1-p$. Consider the following matrix:
$$u=\begin{pmatrix}p&1-p&0&0\\1-p&p&0&0\\0&0&q&1-q\\0&0&1-q&q\end{pmatrix}$$

This matrix is magic, and satisfies the relations in Definition \ref{d65}, which are trivial, the set $F$ having no edges. Assume that $u$ is the corner of a magic matrix $U$ on $\mathbb C^2$, satisfying these relations, and pick a vertex $a\notin F$ which is adjacent to $1,3$, and not adjacent to $2,4$, by using the extension property of $X$. For $i\in F$ we have $U_{ia}=0$, because $U_{ia}$ is orthogonal to the projections $u_{ib}$ with $b\in F$, which sum up to $1$. For $i\notin F$, let $N\subset F$ be the set of neighbors of $i$. The relations give $U_{ia}u_{j1}=0$ for $j\notin N$, and $U_{ia}u_{j2}=0$ for $j\in N$, and since the columns of $u$ sum up to $1$, we obtain the following inequalities:
$$U_{ia}\leq\sum_{j\in N}u_{j1}\quad,\quad U_{ia}\leq1-\sum_{j\in N}u_{j2}$$

The pair of projections on the right is $(0,1),(p,p),(1-p,1-p),(1,0)$ when $N\cap\{1,2\}$ is respectively $\emptyset,\{1\},\{2\},\{1,2\}$. Thus $U_{ia}\leq e$, with $e\in\{0,p,1-p\}$, and by using the columns $3,4$ we obtain in the same way $U_{ia}\leq f$, with $f\in\{0,q,1-q\}$. Since the range of $e$ and the range of $f$ have no common nonzero vector, we conclude that $U_{ia}=0$ for any $i$, which contradicts the fact that the column $a$ of $U$ sums up to $1$.
\end{proof}

Thus, for the Rado graph, the quantum partial automorphisms are not corners of quantum automorphisms, and are not limits of such corners either, on a fixed finite dimensional space, the commutation relations being closed, and this in contrast with what happens for the sets, and in the classical case. Let us mention as well that the quantum partial permutations act on the pointed set $I\cup\{*\}$, by fixing the base point. Indeed, according to \cite{qpp}, when $I$ is finite we have a coaction of $C(\widetilde{S}_I^+)$ on the algebra of functions on $I\cup\{*\}$, given by:
$$\alpha(e_a)=\sum_ie_i\otimes u_{ia}\quad,\quad\alpha(e_*)=e_*\otimes1+\sum_ie_i\otimes(1-R_i)$$

Thus, the point at infinity of Theorem D has a counterpart at the level of the space on which our quantum semigroups act, with a partial permutation being regarded as a map from $I\cup\{*\}$ to itself which fixes $*$, which sends to $*$ the points where it is not defined, and which is injective on the other points. Finally, as an example of a noncompact, nonclassical situation, consider the graph obtained by attaching 4 leaves to each vertex of the line. The quantum group $\mathbb Z\times S_4^+$ acts faithfully on it, with $\mathbb Z$ acting by translations, and with $S_4^+$ permuting the 4 leaves at each vertex, by using the same magic matrix, see \cite{qpp}.

Let us go back now to the algebras $C(\dot{G}^+(X))$ from section 5, in the case where $X$ is finite, and not necessarily connected. In order to compute them, we use:

\begin{definition}\label{d610}
Given a finite connected graph $Y$, with vertex set $J$ and adjacency matrix $d$, and $n\in\mathbb N$, we let $C(G^+(Y)\wr_*\widetilde{S}_n^+)$ be the universal unital $C^*$-algebra generated by the entries of a submagic matrix $e=(e_{rs})$ of size $n$, and by the entries of $n$ matrices of projections $a^{(1)},\ldots,a^{(n)}$ indexed by $J$, having pairwise orthogonal entries on each row and column, with the following relations, where $E_r=\sum_se_{rs}$:
$$\sum_ja^{(r)}_{ij}=\sum_ia^{(r)}_{ij}=E_r\quad,\quad da^{(r)}=a^{(r)}d\quad,\quad[a^{(r)}_{ij},e_{rs}]=0$$
We call $G^+(Y)\wr_*\widetilde{S}_n^+$ the partial free wreath product of $G^+(Y)$ and $\widetilde{S}_n^+$.
\end{definition}

In other words, each $a^{(r)}$ is a magic matrix commuting with $d$, on the range of the projection $E_r$, which is the sum of the row $r$ of $e$, and its entries commute with those of this row. When $e$ is magic we have $E_r=1$, so we obtain $n$ free copies of $C(G^+(Y))$, with the copy $r$ commuting with the row $r$ of $e$, which is the definition of the free wreath product $G^+(Y)\wr_*S_n^+$ of Bichon \cite{bi3}. We can now state our result, with the formula for the quantum automorphism group in (3) being known from \cite{bi3,dkr,meu}:

\begin{theorem}\label{t611}
Let $X$ be a finite graph whose connected components which are quantum isomorphic are isomorphic, so that $X=\sqcup_cn_cX_c$, with the graphs $X_c$ being connected, and pairwise not quantum isomorphic.
\begin{enumerate}
\item For $n$ copies of a connected graph $Y$ we have $\dot{G}^+(nY)=G^+(Y)\wr_*\widetilde{S}_n^+$, with the coordinates being given by $u_{ri,sj}=a^{(r)}_{ij}e_{rs}$.

\item In general, $C(\dot{G}^+(X))$ is the free product of the algebras $C(G^+(X_c)\wr_*\widetilde{S}_{n_c}^+)$.

\item The formula $\Delta(u_{ia})=\sum_ku_{ik}\otimes u_{ka}$ defines a coproduct on $C(\dot{G}^+(X))$, and the quotient by the relations making $u$ magic is the algebra of the quantum automorphism group, which is the dual free product of the quantum groups $G^+(X_c)\wr_*S_{n_c}^+$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Let $u$ be the fundamental matrix of $\dot{G}^+(nY)$, with entries $u_{ri,sj}$, where $r,s$ label the copies of $Y$, and $i,j\in J$. Since the adjacency matrix of $nY$ is $1_n\otimes d$, each block $u^{rs}=(u_{ri,sj})_{ij}$ is a submagic matrix commuting with $d$, so by Proposition \ref{p56} (1) there is a projection $e_{rs}$ such that all the row and column sums of $u^{rs}$ are equal to $e_{rs}$. The matrix $e=(e_{rs})$ is submagic, because for $s\neq s'$ the projections $e_{rs}$ and $e_{rs'}$ are sums of entries on the same row of $u$, and similarly for the columns. We set:
$$a^{(r)}_{ij}=\sum_su_{ri,sj}$$

These are projections, the summands being orthogonal. On each row of $a^{(r)}$ the entries are pairwise orthogonal, being sums of entries on the same row of $u$. On each column, the product $u_{ri,sj}u_{ri',s'j}$ with $i\neq i'$ vanishes at $s=s'$, the entries being on the same column of $u$, and at $s\neq s'$ too, because $u_{ri,sj}\leq e_{rs}$ and $u_{ri',s'j}\leq e_{rs'}$. The row and column sums of $a^{(r)}$ are equal to $\sum_se_{rs}=E_r$, and we have $da^{(r)}=a^{(r)}d$. Finally, since $u_{ri,s'j}e_{rs}=\delta_{ss'}u_{ri,sj}$, we obtain $a^{(r)}_{ij}e_{rs}=u_{ri,sj}$, and by taking adjoints, $e_{rs}a^{(r)}_{ij}=u_{ri,sj}$ too. Thus, the relations in Definition \ref{d610} are satisfied.

Conversely, given $e$ and $a^{(r)}$ as in Definition \ref{d610}, the elements $u_{ri,sj}=a^{(r)}_{ij}e_{rs}$ are projections. On the rows, we have $u_{ri,sj}u_{ri,s'j'}=a^{(r)}_{ij}a^{(r)}_{ij'}e_{rs}e_{rs'}$, which vanishes unless $j=j'$ and $s=s'$. On the columns, we have $u_{ri,sj}u_{r'i',sj}=a^{(r)}_{ij}e_{rs}e_{r's}a^{(r')}_{i'j}$, which vanishes at $r\neq r'$, and at $r=r'$, $i\neq i'$ too. Thus $u$ is submagic, and it commutes with $1_n\otimes d$, because $a^{(r)}$ commutes with $d$. Since $\sum_sa^{(r)}_{ij}e_{rs}=a^{(r)}_{ij}E_r=a^{(r)}_{ij}$ and $\sum_ja^{(r)}_{ij}e_{rs}=E_re_{rs}=e_{rs}$, the 2 constructions are inverse to each other, and this gives the result.

(2) Let $u$ be the fundamental matrix of $\dot{G}^+(X)$, in a faithful representation. By Proposition \ref{p56} (2), its blocks with respect to the connected components are quantum isomorphisms between these components, on certain subspaces, so the blocks relating components which are not quantum isomorphic vanish. Thus $u$ is block diagonal, with respect to the decomposition $X=\sqcup_cn_cX_c$, with each block being a submagic matrix commuting with the adjacency matrix of $n_cX_c$, and with no relations between the blocks. Thus, we have a free product, and the result follows from (1).

(3) The matrix $\Delta(u)$ is submagic and commutes with $d$, as in the proof of Theorem \ref{t57}, the sums being finite. As for the last assertion, this follows from (1,2), and from the above remark about the case where the matrices $e$ are magic. For $n$ copies of a connected graph, this is the formula $G^+(nY)=G^+(Y)\wr_*S_n^+$ from \cite{bi3}, and in general, this is the formula for the quantum automorphism group of a disjoint union of connected graphs, from \cite{dkr,meu}.
\end{proof}

As an illustration, the classical version of $G^+(Y)\wr_*\widetilde{S}_n^+$ consists of the partial permutations $\sigma\in\widetilde{S}_n$, decorated by elements of $G(Y)$, one for each point in the domain of $\sigma$, and for 2 copies of the segment we obtain in this way $1+4\cdot2+2\cdot4=17$ partial symmetries. Observe also the analogy with Theorem \ref{t36}, with the dual free products there being indexed by the types of the free factors, and those here, by the types of the components. In general, when $X$ has connected components which are quantum isomorphic, without being isomorphic, the blocks of $u$ relating them do not vanish, and the algebra $C(\dot{G}^+(X))$ is described by Proposition \ref{p56} (2), in terms of quantum isomorphisms.

Summarizing, the quantum partial permutations provide us with a compact, purely algebraic framework for the various symmetries considered in sections 5-6, with the locally compact quantum groups appearing as ideals, as in Theorem D, and with the quantum permutation groups appearing both as quotients, and as ambient objects, via Proposition \ref{p68}.

\section{Linear quantum groups, local compactness}

We discuss in the remainder of this paper the noncompact quantum groups of Lie type. In the classical case, the isometry groups of the noncompact Riemannian manifolds, such as the Euclidean groups $E_m=\mathbb R^m\rtimes O_m$, are Lie groups, and by van Dantzig, Gleason and Yamabe, the Lie groups and the totally disconnected groups are the building blocks of the locally compact groups, see \cite{hro,mzi,yam}. In the quantum case, the axiomatizations of the locally compact quantum groups, namely the Kac algebras \cite{esc}, the multiplicative unitaries of Baaj and Skandalis \cite{bsk}, and the theory of Kustermans and Vaes \cite{kva}, which is the standard one, see also \cite{mnw}, all start with an analytic object, given in advance: a Haar weight, or a unitary operator on a Hilbert space. In the compact case the situation is different, due to Woronowicz \cite{wo1}. There the starting object is an algebra, generated by the coefficients of a unitary matrix, and the Haar state, the Hilbert space and the analysis come afterwards, as theorems. This is what makes possible the constructions by generators and relations, such as those in sections 1-4.

We have seen in sections 5-6 that this philosophy, with the algebra coming first, works well on the totally disconnected side, thanks to the work in \cite{rva}. Our aim now is to see what it gives on the Lie side. Let us first define the ambient object. In what follows, for a matrix $u=(u_{ij})$ with entries in an algebra we denote by $u^t=(u_{ji})$ its transpose, and when the algebra has an involution, by $\bar{u}=(u_{ij}^*)$ its conjugate. Also, from now on $u\otimes u$ stands for the matrix with entries $\sum_ku_{ik}\otimes u_{kj}$. For the general theory of Hopf algebras, we refer as before to \cite{asc,nat}.

\begin{definition}\label{d71}
We denote by $\mathcal O(GL_N^+)$ the universal complex algebra generated by the entries of $2$ matrices $u,v$ of size $N$, with the relations $uv^t=v^tu=1$ and $vu^t=u^tv=1$, which state that both $u$ and $u^t$ must be invertible, with $v=(u^{-1})^t=(u^t)^{-1}$.
\end{definition}

This is the Hopf algebra of Wang's quantum group $U_N^+$, with the involution forgotten, see \cite{bic,vdw,wan}. Let us record its structure:

\begin{proposition}\label{p72}
The algebra $\mathcal O(GL_N^+)$ is a Hopf algebra, with
$$\Delta(u)=u\otimes u\quad,\quad\Delta(v)=v\otimes v\quad,\quad\varepsilon(u)=\varepsilon(v)=1$$
and with antipode given by $S(u)=v^t$, $S(v)=u^t$, which satisfies $S^2=id$. It has the following $2$ involutions, making it a Hopf $*$-algebra:
\begin{enumerate}
\item The compact involution $u_{ij}^*=v_{ij}$, which gives the Hopf $*$-algebra $\mathcal O(U_N^+)$.

\item The real involution $u_{ij}^*=u_{ij}$, $v_{ij}^*=v_{ij}$, which gives a Hopf $*$-algebra $\mathcal O(GL_N^+(\mathbb R))$.
\end{enumerate}
\end{proposition}

\begin{proof}
The Hopf algebra assertion is well-known, see \cite{bic}. Regarding the involutions, we must check that the relations are preserved. With $u_{ij}^*=u_{ij}$ and $v_{ij}^*=v_{ij}$ we have
$$\Big(\sum_ku_{ik}v_{jk}\Big)^*=\sum_kv_{jk}u_{ik}=(vu^t)_{ji}\quad,\quad\Big(\sum_kv_{ki}u_{kj}\Big)^*=\sum_ku_{kj}v_{ki}=(u^tv)_{ji}$$
so the relations $uv^t=1$, $v^tu=1$ are exchanged with the relations $vu^t=1$, $u^tv=1$. The compact case is similar, and well-known. Finally, $\Delta$ is in both cases a $*$-morphism.
\end{proof}

In order to deal at the same time with the various real forms, we use as well a complex version. We let $\mathcal O(GL_N^+(\mathbb C))$ be the free product of 2 copies of $\mathcal O(GL_N^+)$, with generators $u,v$ and $\bar{u},\bar{v}$, and with the involution exchanging the 2 copies, $u_{ij}^*=\bar{u}_{ij}$, $v_{ij}^*=\bar{v}_{ij}$. This is a Hopf $*$-algebra, with all 4 matrices being corepresentations.

\begin{definition}\label{d73}
A linear quantum group $G\subset GL_N^+(\mathbb C)$ is an abstract object $G$, given by a quotient Hopf $*$-algebra, by a Hopf $*$-ideal, as follows:
$$\mathcal O(GL_N^+(\mathbb C))\to\mathcal O(G)$$
We say that $G$ is real when $\bar{u}=u$, $\bar{v}=v$, that is, when $G\subset GL_N^+(\mathbb R)$, and that $G$ is compact when $\bar{u}=v$, $\bar{v}=u$, that is, when $G\subset U_N^+$.
\end{definition}

Equivalently, $\mathcal O(G)$ is a Hopf $*$-algebra with $S^2=id$, generated as a $*$-algebra by the entries of a matrix $u$ and of its inverse, with $\Delta(u)=u\otimes u$. The condition $S^2=id$, which is the Kac type condition, is imposed for simplicity. Here are the basic examples:

\medskip

(1) The commutative case. When $\mathcal O(G)$ is commutative, its $*$-characters form a closed subgroup $G_{class}\subset GL_N(\mathbb C)$, given by polynomial equations in the entries of $g,\bar{g}$ and of their inverses. Any real algebraic group appears in this way.

\medskip

(2) The compact case. The linear quantum groups $G\subset U_N^+$ are the compact matrix quantum groups of Kac type, in the sense of Woronowicz \cite{wo1}, with $\mathcal O(G)$ being the associated algebra of coefficients, which is a CQG algebra in the sense of \cite{dko}.

\medskip

(3) The group algebras. Given a group $\Gamma=<g_1,\ldots,g_N>$, the diagonal matrix $u=diag(g_i)$ defines a compact linear quantum group, with $\mathcal O(G)=\mathbb C[\Gamma]$ and $g^*=g^{-1}$, which is the abstract dual $G=\widehat{\Gamma}$. When $g_i\to g_i^{-1}$ extends to an automorphism of $\Gamma$, for instance for a free group, the same Hopf algebra has a real involution too, given by $g_i^*=g_i$.

\medskip

Thus, in this framework the noncompactness is not a property of the Hopf algebra, but of the involution. In the commutative case, this corresponds to the fact that a complex algebraic group can have several real forms, such as the compact one, and the split one. As a main example, we have the following construction, which produces free analogues of the orthogonal groups of the real quadratic forms:

\begin{proposition}\label{p74}
Let $J\in GL_n(\mathbb R)$ be a symmetric matrix. The universal algebra
$$\mathcal O(O_J^+)=\mathbb C\left<u_{ij}\,\Big|\,u^tJu=J,\ uJ^{-1}u^t=J^{-1}\right>$$
with the involution $u_{ij}^*=u_{ij}$, defines a real linear quantum group $O_J^+\subset GL_n^+(\mathbb R)$. For $J=1$ we obtain the free orthogonal quantum group $O_n^+$. For $J=diag(1_p,-1_q)$ we obtain a quantum group denoted $O_{pq}^+$, whose classical version is the group $O_{pq}$.
\end{proposition}

\begin{proof}
With $v=JuJ^{-1}$ we have $v^t=J^{-1}u^tJ$, and the relations in Definition \ref{d71} read:
$$uJ^{-1}u^tJ=1\quad,\quad J^{-1}u^tJu=1\quad,\quad JuJ^{-1}u^t=1\quad,\quad u^tJuJ^{-1}=1$$
These are equivalent to the relations in the statement, so $\mathcal O(O_J^+)$ is the quotient of $\mathcal O(GL_n^+)$ by the relation $v=JuJ^{-1}$. Since $w=JuJ^{-1}$ is a corepresentation, we have
$$\Delta(v-w)=(v-w)\otimes v+w\otimes(v-w)$$
and $S(v-w)=u^t-Jv^tJ^{-1}$ vanishes in the quotient. Thus we have a Hopf ideal, which is a $*$-ideal for the real involution, $J$ being real. The last assertions are clear, the algebra at $J=1$ being the one from \cite{dvl,wan}, with its usual involution.
\end{proof}

As a first comment, the Hopf algebra $\mathcal O(O_J^+)$, with the involution forgotten, depends only on the size $n$, up to isomorphism, because over the complex numbers any 2 nondegenerate symmetric forms are equivalent. Thus $O_{pq}^+$ with $p+q=n$ are real forms of the same Hopf algebra, that of $O_n^+$, exactly as in the classical case.

Let us go back now to an arbitrary linear quantum group $G\subset GL_N^+(\mathbb C)$. Since in the noncompact case the coordinates $u_{ij}$ are unbounded, the algebra $\mathcal O(G)$ has in general no enveloping $C^*$-algebra. What we can do, however, is to look at its finite dimensional representations.

\begin{definition}\label{d75}
The matricial points of $G\subset GL_N^+(\mathbb C)$ at level $k\in\mathbb N$ are the $*$-algebra representations $\pi:\mathcal O(G)\to M_k(\mathbb C)$. We denote by $G^{(k)}$ their set, which is topologized via the embedding $\pi\to U=(\pi(u_{ij}))_{ij}$ into $M_N(M_k(\mathbb C))$.
\end{definition}

For $GL_N^+(\mathbb C)$ itself the relations in Definition \ref{d71} show that the space $GL_N^+(\mathbb C)^{(k)}$ consists of the matrices $U\in M_N(M_k(\mathbb C))$ such that $U$ and its block transpose $U^t$ are invertible, with $(U^{-1})^t=(U^t)^{-1}$. For $GL_N^+(\mathbb R)$ we must add the condition that the blocks $U_{ij}$ are self-adjoint, and for $U_N^+$ we obtain the matrices $U$ such that $U$ and $U^t$ are unitary. In general, we have:

\begin{proposition}\label{p76}
The matricial points of $G\subset GL_N^+(\mathbb C)$ have the following properties:
\begin{enumerate}
\item Each $G^{(k)}$ is a locally compact space, stable under unitary conjugation.

\item We have direct sum maps $G^{(k)}\times G^{(l)}\to G^{(k+l)}$.

\item We have product maps $G^{(k)}\times G^{(l)}\to G^{(kl)}$, given by $(U\boxtimes W)_{ij}=\sum_mU_{im}\otimes W_{mj}$, which are associative, with unit the identity matrix $1_N\in G^{(1)}$.

\item $G^{(1)}$ is a closed subgroup of $GL_N(\mathbb C)$, called classical version of $G$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The set $G^{(k)}$ is closed inside the open set of the matrices $U$ such that $U,U^t$ are invertible, because it is given there by polynomial equations in the entries of $U$, of the inverses of $U,U^t$, and their adjoints.

(2,3) These are the maps $(\pi,\rho)\to\pi\oplus\rho$ and $(\pi,\rho)\to(\pi\otimes\rho)\Delta$.

(4) At $k=1$ the product is the usual product of matrices, and $\pi\to\pi S$ gives the inverses.
\end{proof}

Observe that at levels $k\geq2$ the matricial points do not form groups. The above structure is rather that of a graded monoid, in the spirit of free analysis. We say that $G$ is matricial when its matricial points separate the elements of $\mathcal O(G)$. This is the case for the real algebraic groups, with $\mathcal O(G)$ being the algebra of polynomial functions, and for the free real space, studied in section 8 below.

We can now talk about local compactness. A locally compact quantum group $L$ in the sense of Kustermans and Vaes \cite{kva} has a universal $C^*$-algebra, constructed in \cite{kus}, with a coproduct, that we denote by $C_0(L)$. We denote by $L^{(k)}$ the space of nondegenerate representations of $C_0(L)$ on $\mathbb C^k$, with the point-norm topology. These spaces have direct sums, unitary conjugations, and products coming from the coproduct, as above.

\begin{definition}\label{d77}
A linear quantum group $G\subset GL_N^+(\mathbb C)$ is called locally compact when there is a locally compact quantum group $L$ in the sense of \cite{kva}, together with homeomorphisms $G^{(k)}\simeq L^{(k)}$, for any $k\in\mathbb N$, compatible with the direct sums, unitary conjugations, and products.
\end{definition}

This is a working definition, which uses only the finite dimensional representations, and which is meaningful in the matricial case. A finer definition should involve the coordinates $u_{ij}$ themselves, as unbounded elements affiliated with $C_0(L)$, in the sense of Woronowicz \cite{wo3}. We will come back to this point in section 8, in a particular case.

Observe that, by Proposition \ref{p76}, the spaces of matricial points are always locally compact. Thus, the question is not about the topology, but about the Haar weight. In the 2 basic cases, we have the following result:

\begin{theorem}\label{t78}
The following linear quantum groups are locally compact:
\begin{enumerate}
\item The compact ones, $G\subset U_N^+$.

\item The commutative ones, with $L$ being the classical version $G_{class}=G^{(1)}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) For $G\subset U_N^+$ the algebra $\mathcal O(G)$ is a CQG algebra \cite{dko}, whose $*$-representations are all bounded, the matrix $u$ being unitary. Thus $\mathcal O(G)$ has an enveloping $C^*$-algebra $C(G)$, which is the universal $C^*$-algebra of a compact quantum group in the sense of Woronowicz, having the same representations as $\mathcal O(G)$, and we can take $L=G$.

(2) When $\mathcal O(G)$ is commutative, a representation on $\mathbb C^k$ consists of commuting normal matrices, which can be simultaneously diagonalized by a unitary. Thus the matricial points at level $k$ are the direct sums of $k$ points of $G_{class}$, up to unitary conjugation, and the same holds for the representations of $C_0(G_{class})$, with the same topology.
\end{proof}

Observe that the quantum automorphism groups $G^+(X)$ and their compactifications $\dot{G}^+(X)$, from section 5, are not linear quantum groups, their fundamental matrices being infinite. However, their matricial points still make sense, and by Proposition \ref{p56} (1), those of $\dot{G}^+(X)$ are the direct sums of matricial points of $G^+(X)$, and of zero blocks. Thus, in the sense of Definition \ref{d77}, suitably extended, the locally compact object is $G^+(X)$ itself, with the zero blocks, which are degenerate representations, being excluded. Observe that $\dot{G}^+(X)$ is not locally compact in this sense, because its matricial points at level 1, which are the automorphisms of $X$ and the empty map, form a semigroup with a zero element, and not a group.

The above definitions are of course just a first attempt, and we do not know for instance if the matricial points, with their direct sums, conjugations and products, determine a canonical $C^*$-algebra, or what happens beyond the Kac type condition $S^2=id$. We will see however, in what follows, that some conclusions can be drawn, even with these rough definitions.

\section{Isometries of the free real space}

We discuss here the simplest example of a noncompact free object, of connected type, namely the free real space, and then its quantum isometry group. Consider the real line $\mathbb R$, with its coordinate $x$, which satisfies $\Delta(x)=x\otimes1+1\otimes x$. The space $\mathbb R^N$ has $N$ such coordinates, which commute, and we can liberate it, as in \cite{cfb}, by removing the commutation relations between the coordinates, the result being as follows:

\begin{definition}\label{d81}
The free real space $\mathbb R^N_+$ is the real linear quantum group given by
$$\mathcal O(\mathbb R^N_+)=\mathbb C<x_1,\ldots,x_N>\quad,\quad x_i=x_i^*\quad,\quad\Delta(x_i)=x_i\otimes1+1\otimes x_i$$
with its embedding $\mathbb R^N_+\subset GL_{2N}^+(\mathbb R)$ coming from the block diagonal matrix $u$ having as blocks the matrices $\begin{pmatrix}1&x_i\\0&1\end{pmatrix}$, with $i=1,\ldots,N$.
\end{definition}

Here $\mathbb C<x_1,\ldots,x_N>$ is the free algebra, and the matrix $u$ satisfies the relations in Definition \ref{d71}, with $v=(u^{-1})^t$ being obtained by replacing each block by its inverse transpose. The classical version of $\mathbb R^N_+$ is $\mathbb R^N$. As for the matricial points, these are the $N$-tuples of self-adjoint matrices, with the product being the Kronecker sum:
$$(\mathbb R^N_+)^{(k)}=(M_k(\mathbb C)_{sa})^N\quad,\quad x\boxtimes y=(x_i\otimes1+1\otimes y_i)_i$$

Since the free algebra is separated by its finite dimensional self-adjoint representations, $\mathbb R^N_+$ is matricial. More generally, the natural Hilbert space representations of $\mathbb R^N_+$ are the $N$-tuples of strongly continuous one-parameter unitary groups $e^{itx_j}$, which correspond, by Stone's theorem, to the $N$-tuples of self-adjoint operators, possibly unbounded, with no common domain being required. Since
$$e^{it(x_j\otimes1+1\otimes x_j)}=e^{itx_j}\otimes e^{itx_j}$$
these unitaries are group-like. Thus, $\mathbb R^N_+$ should be thought of as being the dual of the free product of $N$ copies of $\mathbb R$. At $N=1$ this is correct, $\mathbb R$ being its own dual. At $N\geq2$ the free product of topological groups $\mathbb R*\ldots*\mathbb R$ exists \cite{mor}, but is not locally compact \cite{mni}, see also \cite{chi} for the nonexistence of coproducts in the category of locally compact groups. These results concern the group topologies on the free product, and the category of locally compact groups, while in our setting what matters are the matricial points, that is, the representations. Our claim is that there is no locally compact replacement at this level either:

\begin{theorem}\label{t82}
Let $N\geq2$. There is no locally compact group $L$, with continuous one-parameter subgroups $\gamma_1,\ldots,\gamma_N:\mathbb R\to L$, such that for any $k\in\mathbb N$:
\begin{enumerate}
\item For any $x\in(M_k(\mathbb C)_{sa})^N$ there is a continuous representation $\pi_x:L\to U_k$ such that $\pi_x(\gamma_j(t))=e^{itx_j}$, for any $j$ and any $t\in\mathbb R$.

\item These representations can be chosen such that $\pi_x\to1$ uniformly on the compact subsets of $L$, when $x\to0$.
\end{enumerate}
\end{theorem}

\begin{proof}
Assume that $(L,\gamma)$ is as in the statement. By the Gleason-Yamabe theorem \cite{mzi,yam}, $L$ has an open subgroup $L'$, having a compact normal subgroup $K$ such that $M=L'/K$ is a Lie group. Since $\gamma_j^{-1}(L')$ is an open subgroup of $\mathbb R$, we have $\gamma_j(\mathbb R)\subset L'$. With $q:L'\to M$ being the quotient map, $q\gamma_j$ is a continuous one-parameter subgroup of a Lie group, so we have $q\gamma_j(t)=\exp(t\xi_j)$, for certain elements $\xi_j$ of the Lie algebra $\mathfrak m$ of $M$.

Let $\mathfrak f_N$ be the free real Lie algebra on $N$ generators. Since $N\geq2$, this is infinite dimensional, while $\mathfrak m$ is finite dimensional. Thus the Lie algebra map $\mathfrak f_N\to\mathfrak m$ sending the generators to the elements $\xi_j$ has a nonzero kernel. We fix a nonzero element $P$ of this kernel. This is a Lie polynomial, satisfying $P(\xi_1,\ldots,\xi_N)=0$.

Now fix $k\in\mathbb N$, and a neighborhood $V$ of $1$ in $U_k$ containing no subgroup other than $\{1\}$. By (2), and since $K$ is compact, there is $\varepsilon>0$ such that $\pi_x(K)\subset V$ for $||x||<\varepsilon$. Since $\pi_x(K)$ is a subgroup, it is trivial. Thus $\pi_x$ factorizes on $L'$ as $\pi_x=\rho_xq$, with $\rho_x:M\to U_k$ being a continuous representation, which is therefore smooth. Its differential is a Lie algebra map $d\rho_x:\mathfrak m\to\mathfrak u_k$, and by differentiating $\rho_x(\exp(t\xi_j))=e^{itx_j}$ we obtain $d\rho_x(\xi_j)=ix_j$. We conclude that we have:
$$P(ix_1,\ldots,ix_N)=d\rho_x(P(\xi_1,\ldots,\xi_N))=0\quad,\quad\forall\,||x||<\varepsilon$$

The left term is a polynomial map in $x\in(M_k(\mathbb C)_{sa})^N$, which vanishes on an open set, so it vanishes everywhere. Since $M_k(\mathbb C)$ is the complexification of $M_k(\mathbb C)_{sa}$, the complex polynomial map $z\to P(z_1,\ldots,z_N)$ vanishes on $M_k(\mathbb C)^N$. This holds for any $k\in\mathbb N$. But $P$ is a nonzero element of the free associative algebra, which contains the free Lie algebra, and a polynomial identity of $M_k(\mathbb C)$ has degree at least $2k$, by Amitsur-Levitzki \cite{ale}. With $2k>\deg P$ we obtain a contradiction.
\end{proof}

Observe that both conditions are needed. At $N=1$ we can take $L=\mathbb R$. Also, at any $N$, consider the abstract free product $\Gamma$ of $N$ copies of $\mathbb R$, and let $L$ be the closure of the image of $\Gamma$ in the product of the unitary groups $U_k$, over all $k$ and all $x\in(M_k(\mathbb C)_{sa})^N$. This is a compact group, satisfying (1), but not (2). In our setting, this compact group corresponds to a discrete version of $\mathbb R^N_+$, having the same matricial points, but with a different topology, the unitary equivalence classes forming now discrete spaces.

The same argument applies to the diagonal subgroup of $GL_N^+(\mathbb R)$, obtained by setting $u_{ij}=0$ for $i\neq j$, which is as follows:

\begin{proposition}\label{p83}
The diagonal subgroup $D_N^+\subset GL_N^+(\mathbb R)$ is given by $\mathcal O(D_N^+)=\mathbb C[F_N]$, with $g_i^*=g_i$, where $g_1,\ldots,g_N$ are the standard generators of the free group. Its matricial points are the $N$-tuples of invertible self-adjoint matrices, with product $(a\boxtimes b)_i=a_i\otimes b_i$, and we have $e^x\boxtimes e^y=e^{x\boxtimes y}$, for any $2$ matricial points $x,y$ of $\mathbb R^N_+$, with the exponentials being taken componentwise.
\end{proposition}

\begin{proof}
When $u=diag(a_i)$, the relations $uv^t=v^tu=1$ show that each $a_i$ is invertible, and that $v=diag(a_i^{-1})$. Thus we obtain the free algebra on the variables $a_i^{\pm1}$, which is the group algebra of $F_N$, with its real involution. The last assertion follows from $e^{x_i}\otimes e^{y_i}=e^{x_i\otimes1+1\otimes y_i}$.
\end{proof}

Thus, the same Hopf algebra $\mathbb C[F_N]$ has 2 real forms: the compact one, which is the free torus $\widehat{F}_N$, the diagonal torus of $U_N^+$, and the real one, which is the diagonal torus of $GL_N^+(\mathbb R)$. By the polar decomposition $a_i=s_i|a_i|$, the representations of $D_N^+$ are those of the free product of $N$ copies of $\mathbb Z_2\times\mathbb R$, and the positive part of $D_N^+$ is $\mathbb R^N_+$, via the exponential. In particular the proof of Theorem \ref{t82}, which only uses the matricial points near the unit, applies to $D_N^+$ as well.

Let us go back now to the Hilbert space representations of $\mathbb R^N_+$. By using the duality theorem of Tatsuuma \cite{tat}, we can remove the one-parameter subgroups from Theorem \ref{t82}, as follows:

\begin{theorem}\label{t84}
Let $N\geq2$. There is no locally compact group $L$ whose unitary representations $\pi$ correspond to the $N$-tuples $x(\pi)$ of self-adjoint operators, on the same Hilbert spaces, with the following conditions being satisfied:
\begin{enumerate}
\item Any $N$-tuple of self-adjoint matrices is of the form $x(\pi)$.

\item Any intertwiner between $\pi,\rho$ intertwines the unitaries $e^{itx_j(\pi)}$ and $e^{itx_j(\rho)}$.

\item $e^{itx_j(\pi\otimes\rho)}=e^{itx_j(\pi)}\otimes e^{itx_j(\rho)}$, for any $\pi,\rho$, and any $j$ and $t\in\mathbb R$.

\item For finite dimensional representations of fixed dimension, if $x(\pi_n)\to0$ then $\pi_n\to1$ uniformly on the compact subsets of $L$.
\end{enumerate}
\end{theorem}

\begin{proof}
Assume that $L$ is such a group. For any $j$ and $t$, the unitaries $W_j^\pi(t)=e^{itx_j(\pi)}$ form a family which is compatible with the intertwiners, by (2), and in particular with the direct sums, and which is compatible with the tensor products, by (3). By Tatsuuma's theorem \cite{tat} there is a unique element $\gamma_j(t)\in L$ such that $W_j^\pi(t)=\pi(\gamma_j(t))$ for any $\pi$. By uniqueness, $\gamma_j$ is a group morphism $\mathbb R\to L$. It is continuous, because in the regular representation the unitaries $W_j(t)$ depend strongly continuously on $t$, and $L$ is homeomorphic to its image there. Now (1) and (4) show that the conditions in Theorem \ref{t82} are satisfied, and we obtain a contradiction.
\end{proof}

Here the conditions (2,3) say that the tensor category of the representations of $L$, with its fiber functor, is that of the representations of $\mathbb R^N_+$, and (1,4) are the conditions from Definition \ref{d77}, at the unit. In particular, $\mathbb R^N_+$ cannot be realized in this sense by a cocommutative locally compact quantum group, these being the duals of the locally compact groups \cite{kva}. Let us mention that a $C^*$-algebraic formulation of all this requires some care. The full free product $C_0(\mathbb R)*\ldots*C_0(\mathbb R)$ has too many representations, because its representations can be degenerate on each factor, and it is not clear that there is a $C^*$-algebra generated by $N$ free unbounded self-adjoint elements, in the sense of \cite{wo3}. This is why we have used the representations themselves, which are canonical.

In the classical case, a closed subgroup of a locally compact group is locally compact. If we believe that the same should hold in the quantum case, we are led to:

\begin{conjecture}\label{c85}
The following linear quantum groups are not locally compact:
\begin{enumerate}
\item The free real space $\mathbb R^N_+$ and the diagonal torus $D_N^+$, with $N\geq2$.

\item $GL_N^+(\mathbb R)$ with $N\geq2$, and $E_m^+$, $O_{m+1,1}^+$ with $m\geq2$.
\end{enumerate}
\end{conjecture}

Here (1) is not a consequence of Theorem \ref{t84}, because Definition \ref{d77} allows a priori models which are not cocommutative, and because it only uses the finite dimensional representations. As for (2), the case of $O_{m+1,1}^+$ comes from the results below, where we will see that this quantum group contains $\mathbb R^m_+$. As for the free real space itself, a natural candidate for replacing the Haar weight is the Haar state of its Bohr compactification, which is the dual of the abstract free product of $N$ copies of $\mathbb R$, this state being a free product of means on almost periodic functions.

Let us discuss now the quantum isometries of the free real space. In the classical case, the stabilizer of a null vector in the group $O_{m+1,1}$ is the Euclidean group $E_m=\mathbb R^m\rtimes O_m$. We construct here the free analogue of this group. Consider the space $\mathbb R^{m+2}$, with basis $e,e_1,\ldots,e_m,f$, and with the symmetric form
$$J=\begin{pmatrix}0&0&1\\0&1_m&0\\1&0&0\end{pmatrix}$$
written in block form. This form has signature $(m+1,1)$, and $e$ is a null vector. The quantum group $O_J^+$ from Proposition \ref{p74} is isomorphic to $O_{m+1,1}^+$, via an orthogonal change of basis, which preserves the real involution.

\begin{definition}\label{d86}
The free Euclidean quantum group $E_m^+\subset O_J^+$ is the stabilizer of the vector $e$, obtained by imposing the relations $u_{ee}=1$, and $u_{ie}=u_{fe}=0$ for any $i$.
\end{definition}

Here the relations say that $ue=e$, and they define a Hopf $*$-ideal, as for any vector fixed by a corepresentation: if $\xi$ is a vector with real entries, and $\eta=u\xi-\xi$, then $\Delta(\eta_i)=\sum_ku_{ik}\otimes\eta_k+\eta_i\otimes1$, and the antipode sends $\eta$ to $u^{-1}\xi-\xi=-u^{-1}\eta$.

Before computing $E_m^+$, let us discuss the general picture. On the positive side, there are several known constructions of noncompact locally compact quantum groups which are in the spirit of the compact liberation theory. First, we have the quantum automorphism groups of the connected locally finite graphs \cite{rva}, discussed in sections 5-6, which are free versions of totally disconnected groups. Second, the Drinfeld double of any compact quantum group is locally compact, as in the construction of the quantum Lorentz group by Podles and Woronowicz \cite{pwo}, and this applies to the free quantum groups. Third, the half-liberation and twisting operations from the compact case have noncompact analogues. Indeed, the half-liberation of $O_N$ can be described by using a crossed product by $\mathbb Z_2$, by \cite{bdu}, and the twisting is a cocycle twisting along the diagonal subgroup $\mathbb Z_2^N$. One can expect these constructions to work for $GL_N(\mathbb R)$ and $GL_N(\mathbb C)$ too, with the result being locally compact, see \cite{dco,fva,kas} for the cocycle twists.

The common feature of these examples is that their group dual subgroups are duals of locally compact groups. In the compact case such subgroups are the tori, see \cite{tgp}, whose groups are discrete, and the statement is empty. In the noncompact case there are 3 types of such subgroups, corresponding in the classical case to the Jordan decomposition: the compact ones, the split ones, which are duals of quotients of free products of copies of $\mathbb Z_2\times\mathbb R$, as in Proposition \ref{p83}, and the unipotent ones, as in Definition \ref{d81}. The above considerations suggest that local compactness can be read on these subgroups. However, it was shown in \cite{tgp} that the group dual subgroups of a compact quantum group can be too small for detecting its analytic properties, and that one must use instead the group dual subgroups of the cocycle twists of its quantum quotients, with a quantum quotient being given by a Hopf $*$-subalgebra generated by the coefficients of a corepresentation. We will formulate a question in this sense, at the end of this section. Back now to $E_m^+$, we have the following result, which is the first half of Theorem E:

\begin{theorem}\label{t87}
The fundamental corepresentation of $E_m^+$ is of the form
$$u=\begin{pmatrix}1&a&c\\0&w&b\\0&0&1\end{pmatrix}$$
with $w=(w_{ij})$ being a square matrix, and $\mathcal O(E_m^+)$ is the universal $*$-algebra generated by self-adjoint variables $w_{ij}$ and $b_i$, with the following relations:
$$ww^t=w^tw=1\quad,\quad\sum_i[w_{ij},b_i]=0\quad\forall j$$
The other entries are given by $a_j=-\sum_iw_{ij}b_i$ and $c=-\frac{1}{2}\sum_ib_i^2$, and we have:
$$\Delta(w_{ij})=\sum_lw_{il}\otimes w_{lj}\quad,\quad\Delta(b_i)=b_i\otimes1+\sum_lw_{il}\otimes b_l$$
The quotient by the relations $b=0$ is $\mathcal O(O_m^+)$, and the quotient by the relations $w=1$ is $\mathcal O(\mathbb R^m_+)$. Thus $O_m^+\subset E_m^+$ and $\mathbb R^m_+\subset E_m^+$, and the classical version of $E_m^+$ is $E_m$.
\end{theorem}

\begin{proof}
We use indices $\alpha,\beta\in\{e,1,\ldots,m,f\}$. With $J$ as above, we have:
$$(u^tJu)_{\alpha\beta}=u_{e\alpha}u_{f\beta}+u_{f\alpha}u_{e\beta}+\sum_iu_{i\alpha}u_{i\beta}$$
$$(uJu^t)_{\alpha\beta}=u_{\alpha e}u_{\beta f}+u_{\alpha f}u_{\beta e}+\sum_iu_{\alpha i}u_{\beta i}$$

Since the first column of $u$ is that of the identity, the first formula at $\alpha=e$ gives $u_{f\beta}=J_{e\beta}$, so the last row of $u$ is that of the identity too, and $u$ is as in the statement. The remaining relations $u^tJu=J$ are then as follows, at $(\alpha,\beta)=(j,l),(j,f),(f,l),(f,f)$:
$$\sum_iw_{ij}w_{il}=\delta_{jl}\quad,\quad a_j+\sum_iw_{ij}b_i=0\quad,\quad a_l+\sum_ib_iw_{il}=0\quad,\quad2c+\sum_ib_i^2=0$$

Thus $w^tw=1$, the entries $a_j$ and $c$ are as in the statement, and by comparing the 2 formulae of $a_j$ we obtain the commutation relations in the statement. As for the relations $uJu^t=J$, recall that $J^{-1}=J$, these are as follows, at $(\alpha,\beta)=(j,l),(e,j),(j,e),(e,e)$:
$$\sum_iw_{ji}w_{li}=\delta_{jl}\quad,\quad b_j+\sum_ia_iw_{ji}=0\quad,\quad b_j+\sum_iw_{ji}a_i=0\quad,\quad2c+\sum_ia_i^2=0$$

The first one is $ww^t=1$. The next 2 follow from the previous relations, by inserting the 2 formulae of $a_i$ and using $ww^t=1$, and the last one follows too, by writing $a_i^2$ as a product of these 2 formulae. All the other relations are trivially satisfied, and this gives the presentation result. The formulae of the coproduct come from $\Delta(u)=u\otimes u$.

Regarding now the quotients, at $b=0$ we have $a=0$, $c=0$, and we obtain the algebra of $O_m^+$. At $w=1$ the commutation relations disappear, so we obtain the free algebra on the self-adjoint variables $b_i$, which satisfy $\Delta(b_i)=b_i\otimes1+1\otimes b_i$, and so the algebra of $\mathbb R^m_+$. Finally, in the commutative case we obtain the matrices having $e$ as fixed vector in the group $O_{m+1,1}$, which form the group $E_m$.
\end{proof}

Thus $E_m^+$ is a kind of semidirect product of $O_m^+$ by $\mathbb R^m_+$, with the coproduct of $b$ being the usual one for a group of affine isometries, and with the rotations and translations being related only by the commutation relations $\sum_i[w_{ij},b_i]=0$. At $m=1$ we obtain $[w,b]=0$ with $w^2=1$, so $E_1^+=E_1$ is classical. At $m\geq2$ the translations are free, and Theorem \ref{t84} applies to them. This is what leads to Conjecture \ref{c85} (2).

In the classical case, $E_m$ is the isometry group of $\mathbb R^m$. In order to formulate a free analogue of this fact, observe that the matrix formed by the last $m+1$ rows and columns of the matrix $u$ from Theorem \ref{t87} is a corepresentation of $E_m^+$, whose entries generate $\mathcal O(E_m^+)$. We have the following result, which is the second half of Theorem E:

\begin{proposition}\label{p88}
Let $G\subset GL_{m+1}^+(\mathbb R)$ be a real linear quantum group, having a fundamental corepresentation of the form $\begin{pmatrix}w&b\\0&1\end{pmatrix}$, with $w$ being a square matrix of size $m$.
\begin{enumerate}
\item The formula $\Phi(x_i)=b_i\otimes1+\sum_lw_{il}\otimes x_l$ defines a coaction of $\mathcal O(G)$ on $\mathcal O(\mathbb R^m_+)$.

\item This coaction preserves the distance, in the sense that the diagonal coaction on the free product of $2$ copies of $\mathcal O(\mathbb R^m_+)$, with coordinates $x_i$ and $y_i$, fixes the element $\sum_i(x_i-y_i)^2$, precisely when $w^tw=1$.

\item The quantum group $E_m^+$ is the universal one acting in this way, by preserving the distance.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Since $\mathcal O(\mathbb R^m_+)$ is the free algebra on the self-adjoint variables $x_i$, and the elements $b_i$ and $w_{il}$ are self-adjoint, $\Phi$ is a well-defined morphism of $*$-algebras. The formula $\Delta(u)=u\otimes u$ gives $\Delta(w_{ij})=\sum_lw_{il}\otimes w_{lj}$ and $\Delta(b_i)=b_i\otimes1+\sum_lw_{il}\otimes b_l$, and we obtain:
$$(id\otimes\Phi)\Phi(x_i)=b_i\otimes1\otimes1+\sum_lw_{il}\otimes b_l\otimes1+\sum_{lk}w_{il}\otimes w_{lk}\otimes x_k=(\Delta\otimes id)\Phi(x_i)$$

Since $\varepsilon(w)=1$ and $\varepsilon(b)=0$ we have $(\varepsilon\otimes id)\Phi=id$ too, so $\Phi$ is a coaction.

(2) The free product is the free algebra on the variables $x_i,y_i$, and the diagonal coaction, given by $\Phi$ on each copy, maps $z_i=x_i-y_i$ to $\sum_lw_{il}\otimes z_l$. Thus, we have:
$$\sum_iz_i^2\to\sum_{lk}(w^tw)_{lk}\otimes z_lz_k$$

Since the products $z_lz_k$ are linearly independent, the element on the right equals $1\otimes\sum_lz_l^2$ precisely when $w^tw=1$.

(3) Let $G$ be as in the statement, with $w^tw=1$. The inverse of $u$ is of the same form, with bottom row $(0,1)$, so $w$ is invertible, and we obtain $w^{-1}=w^t$, and so $ww^t=1$. Thus, the inverse of $u$ is the matrix having $w^t$ and $-w^tb$ as upper blocks. Since $G$ is real, the entries of this matrix are self-adjoint, and for the elements $(w^tb)_j=\sum_iw_{ij}b_i$ this reads $\sum_i[w_{ij},b_i]=0$. Thus the relations in Theorem \ref{t87} are satisfied, and $\mathcal O(G)$ is a quotient of $\mathcal O(E_m^+)$. Conversely, $E_m^+$ is of the type in the statement, with respect to the above corepresentation, whose inverse has $w^t$ and $-w^tb=a^t$ as upper blocks, and so has self-adjoint entries. Indeed, the transposes of these 2 matrices are inverse to each other too, by the relations $b_j+\sum_ia_iw_{ji}=0$ and $\sum_i[w_{ij},b_i]=0$, found in the proof of Theorem \ref{t87}.
\end{proof}

Thus, $E_m^+$ is the quantum isometry group of the free real space, among the real linear quantum groups acting affinely. Let us mention that the Hopf algebras of the nondegenerate bilinear forms go back to \cite{dvl}, and that affine coproducts of the above type appear in the theory of the inhomogeneous quantum groups of Podles and Woronowicz \cite{pw2}, what is specific here being the stabilizer of the null vector, with free translations, and its universality property. Observe that the commutation relations $\sum_i[w_{ij},b_i]=0$ come from the self-adjointness of the entries of $u^{-1}$, which is automatic in the classical case, and which is equivalent to the Kac type condition $S^2=id$. Indeed, without these relations we still have a Hopf $*$-algebra, with antipode given by $S(b_j)=-\sum_iw_{ij}b_i$, and by using $ww^t=w^tw=1$ we see that $S^2(b)=b$ is equivalent to $w^tb=(b^tw)^t$, which are the above relations.

Observe also that the Hopf $*$-subalgebra of $\mathcal O(E_m^+)$ generated by the variables $w_{ij}$ is isomorphic to $\mathcal O(O_m^+)$, as shown by the quotient map given by $b=0$. Thus $O_m^+$ is both a quantum subgroup and a quantum quotient of $E_m^+$, exactly as in the classical case, where $O_m$ is the linear part of $E_m$. Let us record as well the structure of the diagonal subgroup of $E_m^+$, obtained by setting $w_{ij}=0$ for $i\neq j$. With $s_i=w_{ii}$, the relations become $s_i^2=1$ and $[s_i,b_i]=0$, so we obtain the free product of $m$ copies of the commutative algebra generated by 2 self-adjoint variables $s,b$, with $s^2=1$, which is the algebra of polynomial functions on the group $E_1=\mathbb R\rtimes\mathbb Z_2$. Thus, the diagonal subgroup of $E_m^+$ is the free product of $m$ copies of the classical group $E_1$, taken at the level of the algebras of functions, in analogy with the fact that the diagonal subgroup of $E_m$ is the product of $m$ copies of $E_1$. This is one more illustration of the mechanism replacing the products by free products.

Finally, the above constructions have analogues for the quadratic forms of arbitrary signature. Given $J=diag(1_p,-1_q)$ with $p+q=m$, consider the real linear quantum group $P_{pq}^+\subset GL_{m+1}^+(\mathbb R)$ which is universal with the property of having a fundamental corepresentation as in Proposition \ref{p88}, with $w^tJw=J$. As before, the entries $w_{ij},b_i$ are self-adjoint, we have $wJw^t=J$ too, and the remaining relations are $\sum_iJ_{ii}[w_{ij},b_i]=0$. This quantum group is the universal one acting affinely on $\mathbb R^m_+$, by preserving the element $\sum_iJ_{ii}(x_i-y_i)^2$, and its classical version is the group $\mathbb R^m\rtimes O_{pq}$, which at $p=3$, $q=1$ is the Poincar\'e group. Let us go back now to the quantum groups $O_{pq}^+$ from section 7. We know from the above that $O_{m+1,1}^+$ contains the free real space $\mathbb R^m_+$, and in order to deal with the general case, the idea will be that of looking at the diagonal subgroups. We have:

\begin{proposition}\label{p89}
Let $p\geq q\geq1$, and write the quadratic form of signature $(p,q)$ as an orthogonal sum of $p-q$ lines, and of $q$ hyperbolic planes. With respect to the corresponding basis, the diagonal subgroup $T_{pq}\subset O_{pq}^+$ is the group dual given by $\mathcal O(T_{pq})=\mathbb C[\mathbb Z_2^{*(p-q)}*\mathbb Z^{*q}]$, with the standard generators being self-adjoint. Thus $T_{11}$ is the classical group $\mathbb R^*$, and in all the other cases, $T_{pq}$ contains the group dual $T$ given by $\mathcal O(T)=\mathbb C[\mathbb Z*\mathbb Z_2]$, with the standard generators $a,s$ being self-adjoint.
\end{proposition}

\begin{proof}
With $J$ being the direct sum of the identity matrix of size $p-q$, and of $q$ copies of the matrix having $0$ on the diagonal, and $1$ elsewhere, we have $O_J^+\simeq O_{pq}^+$, via an orthogonal change of basis. For a diagonal matrix $u$, with entries $s_i$ on the lines, and $a_j,a_j'$ on the hyperbolic planes, the relations $u^tJu=J$ and $uJu^t=J$ read $s_i^2=1$ and $a_ja_j'=a_j'a_j=1$. Thus the quotient of $\mathcal O(O_J^+)$ by the relations $u_{ij}=0$ with $i\neq j$ is the free product of $p-q$ copies of $\mathbb C[\mathbb Z_2]$ and of $q$ copies of $\mathbb C[\mathbb Z]$, with the generators $s_i,a_j$ being self-adjoint. At $p=q=1$ we obtain the algebra $\mathbb C[a,a^{-1}]$ with $a=a^*$, which is commutative, with the characters being given by $a\to\lambda$, with $\lambda\in\mathbb R^*$. In the other cases we have at least 2 generators, and by setting the other generators equal to $1$, and by assuming if needed that the second generator has square $1$, we obtain the algebra $\mathbb C[\mathbb Z*\mathbb Z_2]$.
\end{proof}

The matricial points of $T$ are the pairs $(a,s)$ formed by an invertible self-adjoint matrix, and a symmetry, with products $(a,s)\boxtimes(a',s')=(a\otimes a',s\otimes s')$. Thus $T$ should be thought of as being the dual of the free product $(\mathbb R\times\mathbb Z_2)*\mathbb Z_2$, with the one-parameter subgroup of the copy of $\mathbb R$ corresponding to the unitaries $|a|^{it}$. As in the case of the free real space, there is no locally compact group doing the job, and we have the following analogue of Theorem \ref{t82}:

\begin{theorem}\label{t810}
There is no locally compact group $L$, with a continuous one-parameter subgroup $\gamma:\mathbb R\to L$, and with an element $s\in L$ satisfying $s^2=1$, such that for any $k\in\mathbb N$:
\begin{enumerate}
\item For any self-adjoint matrix $x\in M_k(\mathbb C)$ and any symmetry $\sigma\in U_k$ there is a continuous representation $\pi_{x\sigma}:L\to U_k$ such that $\pi_{x\sigma}(\gamma(t))=e^{itx}$ for any $t\in\mathbb R$, and $\pi_{x\sigma}(s)=\sigma$.

\item These representations can be chosen such that $\pi_{x\sigma}\to\pi_{0\sigma}$ uniformly on the compact subsets of $L$ when $x\to0$, and with $\pi_{0\sigma}$ being trivial on an open subgroup $L_0\subset L$, not depending on $k$ and $\sigma$.
\end{enumerate}
\end{theorem}

\begin{proof}
Assume that $(L,\gamma,s)$ is as in the statement. By the Gleason-Yamabe theorem, applied to $L_0$, we can find an open subgroup $L'\subset L_0$, having a compact normal subgroup $K$ such that $M=L'/K$ is a Lie group. As in the proof of Theorem \ref{t82}, the one-parameter subgroups $\gamma(t)$ and $\gamma'(t)=s\gamma(t)s$ take their values in $L'$, and with $q:L'\to M$ being the quotient map, we have $q\gamma(t)=\exp(t\xi_1)$ and $q\gamma'(t)=\exp(t\xi_2)$, for certain elements $\xi_1,\xi_2$ of the Lie algebra of $M$. The free Lie algebra on 2 generators being infinite dimensional, we can find a nonzero Lie polynomial $P$ such that $P(\xi_1,\xi_2)=0$.

Now fix $k\in\mathbb N$, a neighborhood $V$ of $1$ in $U_{2k}$ containing no subgroup other than $\{1\}$, and let $\sigma\in U_{2k}$ be the symmetry exchanging the 2 copies of $\mathbb C^k$. Since $\pi_{0\sigma}$ is trivial on $K\subset L_0$, by (2) there is $\varepsilon>0$ such that $\pi_{x\sigma}(K)\subset V$ for $||x||<\varepsilon$, and so $\pi_{x\sigma}(K)$ is trivial. Thus $\pi_{x\sigma}$ factorizes on $L'$ through a smooth representation $\rho_x:M\to U_{2k}$, and by differentiating the formulae $\rho_x(\exp(t\xi_1))=e^{itx}$ and $\rho_x(\exp(t\xi_2))=\sigma e^{itx}\sigma$ we obtain $d\rho_x(\xi_1)=ix$ and $d\rho_x(\xi_2)=i\sigma x\sigma$. We conclude that we have $P(ix,i\sigma x\sigma)=0$, for any $||x||<\varepsilon$. With $x=diag(x_1,x_2)$ we have $\sigma x\sigma=diag(x_2,x_1)$, and so we obtain $P(ix_1,ix_2)=0$, for any 2 self-adjoint matrices $x_1,x_2\in M_k(\mathbb C)$ which are small enough. As in the proof of Theorem \ref{t82}, this shows that $P$ is a polynomial identity of $M_k(\mathbb C)$, for any $k$, which is impossible.
\end{proof}

Here the conditions are those from Theorem \ref{t82}, adapted to the present setting. Indeed, at $x=0$ the matricial point $(1,\sigma)$ is, up to a unitary conjugation, a direct sum of copies of the points $(1,1)$ and $(1,-1)$ at level 1, which must correspond to the trivial representation of $L$, and to a character $\chi:L\to\{\pm1\}$, so we can take $L_0=\ker\chi$. Summarizing, by Proposition \ref{p89}, the noncompact quantum groups $O_{pq}^+$ contain free products of the above type, with $O_{11}^+$ being the only exception. Regarding now this latter quantum group, the result is as follows:

\begin{proposition}\label{p811}
The quantum group $O_{11}^+$ has the following properties:
\begin{enumerate}
\item With respect to a hyperbolic basis, the entries $a,b,c,d$ of the fundamental corepresentation are self-adjoint, and satisfy $ab=-ba$, $ac=-ca$, $bd=-db$, $cd=-dc$, $ad=da$, $bc=cb$ and $ad+bc=1$. Thus $O_{11}^+=SL_{-1}(2,\mathbb R)$ is a real form of the Hopf algebra of $SL_{-1}(2)$.

\item We have an embedding of Hopf $*$-algebras $\mathcal O(O_{11}^+)\subset\mathcal O(H)\rtimes\mathbb Z_2$, mapping each coordinate $x$ to the element $x_0g$, where $H\simeq SL_2(\mathbb R)$ is the group of the matrices in $SL_2(\mathbb C)$ having real diagonal entries, and purely imaginary off-diagonal entries, with coordinates $x_0$, and where $\mathbb Z_2=<g>$ acts by conjugation by $diag(1,-1)$.

\item The irreducible matricial points of $O_{11}^+$ have dimension $1$ or $2$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) With $u$ being the matrix having $a,b$ on the first row, and $c,d$ on the second row, and with $J$ being as in the proof of Proposition \ref{p89}, the matrix $u^tJu$ has $ac+ca,ad+cb$ on the first row, and $da+bc,bd+db$ on the second row, and the matrix $uJu^t$ has $ab+ba,ad+bc$ on the first row, and $da+cb,cd+dc$ on the second row. By setting these 2 matrices equal to $J$ we obtain the relations in the statement, which are those defining $SL_q(2)$, at $q=-1$.

(2) Inside the crossed product, we have $gx_0=\pm x_0g$, with the sign being $+$ for $a_0,d_0$, and $-$ for $b_0,c_0$. Thus $a_0g\cdot b_0g=-a_0b_0$ and $b_0g\cdot a_0g=a_0b_0$, and the other relations in (1) follow in the same way, the last one coming from $a_0d_0-b_0c_0=1$. Also, since $a_0,d_0$ are self-adjoint, $b_0,c_0$ are anti-self-adjoint, and $g=g^*$, the elements $x_0g$ are self-adjoint. Thus we have a morphism of $*$-algebras as in the statement, which commutes with the comultiplications, $g$ being group-like, and which is injective, this being an instance of the graded twisting construction from \cite{bny}.

(3) The relations in (1) show that the elements $a^2,b^2,c^2,d^2$ and $ad,bc$ are central, so in an irreducible representation they are scalars. If $b=c=0$ or $a=d=0$ the representation is commutative, so its dimension is $1$. Otherwise we can find $x\in\{a,d\}$ and $y\in\{b,c\}$ which are invertible, and anticommute, so which generate a copy of $M_2(\mathbb C)$. The other 2 coordinates are then scalar multiples of $x,y$, as one can see by multiplying them by $x^{-1}$ or $y^{-1}$, which produces central elements, and so the dimension is $2$.
\end{proof}

The crossed product in (2) is the algebra of the semidirect product of $SL_2(\mathbb R)$ by the dual of $\mathbb Z_2$, which is a locally compact quantum group, and $O_{11}^+$ appears as its quotient by a central subgroup of order $2$. Thus $O_{11}^+$ is a twist of $SL_2(\mathbb R)$, in the same way as its compact form $O_2^+$ is a twist of $SU_2$, see \cite{bny}, and should be locally compact, the missing point being the identification of the matricial points of this quotient, with their topology. We are led to the following statement:

\begin{conjecture}\label{c812}
Given $p\geq q$, the quantum group $O_{pq}^+$ is locally compact precisely when $q=0$, where this quantum group is compact, and when $p=q=1$.
\end{conjecture}

This conjecture, which extends Conjecture \ref{c85} (2), is supported by the above results, and is in tune with the result of Woronowicz in \cite{wo2}, stating that the quantum group $SU_q(1,1)$ does not exist at the $C^*$-algebra level, the Hopf algebra of $O_{21}^+$ being a real form of the Hopf algebra of $O_3^+$, which has the same corepresentations as the Hopf algebra of $SL_q(2)$ with $q+q^{-1}=-3$, see \cite{int}. Let us mention as well that Koelink and Kustermans constructed in \cite{kku} a locally compact quantum group which is a deformation of the normalizer of $SU_{11}$ in $SL_2(\mathbb C)$, an extension by $\mathbb Z_2$ being needed there, a bit as for $O_{11}^+$ above. Observe however that all this relies on the idea that the quantum subgroups of the locally compact quantum groups should be locally compact, and we do not know if this is true, in our setting, the problem being that of constructing the Haar weights.

Here is a table summarizing the situation, with the group dual subgroups in the middle column having no locally compact group model, in the sense of Theorem \ref{t84} and Theorem \ref{t810}, except for the last one, which is classical, and with the last column referring to Definition \ref{d77}:
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{|l|l|l|}
\hline
Quantum group&Group dual subgroup&Locally compact\\
\hline
$\mathbb R^N_+$ and $D_N^+$ with $N\geq2$&The quantum group itself&Conjecturally no\\
\hline
$GL_N^+(\mathbb R)$ with $N\geq2$&$D_N^+$&Conjecturally no\\
\hline
$E_m^+$ with $m\geq2$&$\mathbb R^m_+$&Conjecturally no\\
\hline
$O_{pq}^+$ with $p\geq q\geq1$, $p\geq2$&$T$&Conjecturally no\\
\hline
$O_{11}^+$&$\mathbb R^*$&Conjecturally yes\\
\hline
\end{tabular}
\end{center}

Summarizing, on the Lie side the quantum isometry groups can be constructed, and computed, at the algebraic level, exactly as in the compact and in the totally disconnected cases, but the analytic picture is different. By Theorem \ref{t84} the free real space is not the dual of a locally compact group, in the sense that no such group has the right representation theory, and according to Conjecture \ref{c85} and Conjecture \ref{c812}, which concern the weaker requirements in Definition \ref{d77}, the free Euclidean quantum groups, and the noncompact free orthogonal quantum groups, with $O_{11}^+$ excepted, should not be locally compact. Understanding what replaces the Haar weights, for such quantum groups, is the main problem that we would like to raise here.

\end{document}